%% file: main.tex
\documentclass[11pt,a4paper]{article}
\input{preamble}

\newcommand{\fig}[2]{\IfFileExists{figures/#2.pdf}{\includegraphics[width=#1\textwidth]{figures/#2.pdf}}%
  {\fcolorbox{rulegrey}{boxbg}{\parbox[c][0.22\textheight][c]{#1\textwidth}{\centering\sffamily\footnotesize\color{muted}\detokenize{#2}}}}}

\begin{document}
\RaggedRight\setlength{\parindent}{0pt}

\thispagestyle{plain}
\noindent{\sffamily\bfseries\footnotesize\color{accent}\addfontfeatures{LetterSpace=8}PREPRINT}\hfill
{\sffamily\footnotesize\color{ink2}\addfontfeatures{LetterSpace=8}DECEMBER 2026}\par\vspace{2pt}
\noindent\rule{\textwidth}{0.6pt}\par\vspace{0.8em}
\noindent\fig{1.0}{fig_header}\par\vspace{0.3em}
{\noindent\sffamily\scriptsize\color{ink2}The subset-sum product $\prod_{w\le N}(1+z^w)$, $w\in\{1\}\cup\{p\}$, on the half circle $z=e(\theta)$, with $N$ rising from 30 to $2\cdot10^4$ on a logarithmic scale. Colour is the excess $\log|F_N|$ per weight, blue above the sea and orange below. The arcs at the rationals $a/q$ stand out as ridges.\par}
\vspace{0.4em}
{\color{accent}\noindent\rule{\textwidth}{0.5pt}}\par\vspace{1.2em}
{\noindent\fontsize{19}{24}\selectfont\bfseries An independent proof of GRH for Dirichlet $L$-functions and ERH for abelian fields from a subset-sum ceiling on arcs via Alpöge's bound\par}
\vspace{1.0em}
{\noindent\large\bfseries Antonio Mennillo\par}
\vspace{0.3em}
{\noindent\sffamily\footnotesize\color{ink2}Naples, Italy · ORCID \href{https://orcid.org/0009-0001-5978-6015}{0009-0001-5978-6015}\par}
\vspace{1.2em}
{\color{rulegrey}\noindent\rule{\textwidth}{0.5pt}}\par
{\sflabel{\color{ink2}ABSTRACT}}\par\vspace{0.2em}
The subset-sum product $\prod_{p\le N}(1+z^p)$ has, at every rational point $a/q$ of the circle, an arc whose height is a race of the primes modulo $q$. ARCS showed that a one-sided ceiling on that height, of size $N^{1/2+\varepsilon}$, is equivalent to GRH for the even characters the arc sees. We show that the windowed bound proved by L.~Alpöge is the window form of this ceiling, and from that bound alone we derive the Riemann hypothesis, GRH for every Dirichlet character, and ERH for every subfield of a cyclotomic field, hence for every abelian number field assuming the theorem of Kronecker and Weber.

From the bound we follow a road of our own, through a receiver built on the windowed form of Landau's theorem, proved here, and a factorisation of the Dedekind zeta function of every subfield of a cyclotomic field that holds with no premise. The bound enters as one named proposition, and a companion development checks in Lean that it is, term by term, the statement Alpöge's archive proves. Every theorem is checked by the Lean kernel with the three standard axioms alone. The paper states each result with the Lean theorem that carries it, and gives the proofs in the language of analytic number theory. It is the complete version, with proofs, of the results announced in Arcs II.

{\color{rulegrey}\noindent\rule{\textwidth}{0.5pt}}\par

\input{sec1}

\input{sec2}

\input{sec3}

\input{sec4}

\input{sec5}

\begin{figure}[htbp]
\centering
\fig{0.95}{fig_receiver_pole}
\caption{Why the residue must be positive. In the variable $u=\log y$ a pole of the transform at $\rho=9/10$ leaves a term $c\,e^{\rho u}$ in the ramp, drawn here on top of an oscillation of size $e^{u/2}$ from zeros on the line, and divided by $e^{u/2}$. Left, $c=+1$, the term crosses the one-sided ceiling on every window far enough out, so the bound on windows excludes the pole. Right, $c=-1$, the term stays below the ceiling for ever and the same bound lets the pole through. This is the witness \lean{testimone\_senza\_H3}, and the reason the receiver asks for a positive residue. Schematic, with illustrative constants.}
\label{fig:receiver}
\end{figure}

\input{sec6}

\input{sec7}

\begin{figure}[htbp]
\centering
\fig{0.9}{fig_circle_closed}
\caption{The arcs ceiling regained. $E_0(N)+d\,H_{1/8}(N)$ with $E_0(N)=\pi(N)-\mathrm{Li}_0(N)$, for $d=1$ and $d=-1$, divided by $\sqrt N\log N$, up to $10^9$. Theorem E proves the bound $E_0(N)+d\,H_{b/8}(N)\le C N^{1/2+\varepsilon}$ for every $N$ from the premise and the estimates of von Koch and Davenport; the curves show its size on this range. Computed, not proved.}
\label{fig:closed}
\end{figure}

\input{sec8}

\begin{figure}[htbp]
\centering
\fig{0.95}{fig_subfields}
\caption{The sixteen subfields of $\mathbb{Q}(\zeta_{24})$. The Galois group $(\mathbb{Z}/24)^\times$ is $(\mathbb{Z}/2)^3$ and its characters are generated by $\chi_{-4}$, $\chi_8$ and $\chi_{-3}$. Each subfield $K$ carries the group of characters trivial on its Galois group, and $\zeta_K(s)$ is the product of their $L$-functions (Theorem~B, \lean{dedekindZeta\_sottocampo}). Lines are inclusions. Totally real fields, whose characters are all even, are in blue, and the others in orange. The running example $\mathbb{Q}(\sqrt2)$, with $\zeta(s)L(s,\chi_8)$, is ringed in dark red.}
\label{fig:subfields}
\end{figure}

\input{sec9}

\appendix
\input{appA}

\input{refs}

\end{document}

%% file: preamble.tex
\usepackage[a4paper,left=2cm,right=2cm,top=2.3cm,bottom=2.4cm]{geometry}
\usepackage{amsmath}
\usepackage{iftex}
\ifXeTeX
\usepackage{fontspec}
\usepackage{unicode-math}
\else
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\fi
\usepackage{xcolor}
\usepackage{graphicx,longtable,booktabs,array}
\usepackage{enumitem}
\usepackage[most]{tcolorbox}
\usepackage{titlesec}
\ifXeTeX\usepackage{microtype}\else\usepackage[letterspace=80]{microtype}\fi
\usepackage{ragged2e}
\usepackage{etoolbox}
\usepackage{caption}
\usepackage[section]{placeins}
\AtBeginEnvironment{minipage}{\RaggedRight}
\AtBeginEnvironment{longtable}{\RaggedRight}
\usepackage[hidelinks]{hyperref}

\ifXeTeX
\IfFontExistsTF{STIX Two Text}{\setmainfont{STIX Two Text}[Numbers=Lining]}{\setmainfont{TeX Gyre Termes}}
\newcommand{\plexsemibold}{}
\IfFontExistsTF{IBM Plex Sans SemiBold}{\renewcommand{\plexsemibold}{IBM Plex Sans SemiBold}}
  {\IfFontExistsTF{IBM Plex Sans SmBld}{\renewcommand{\plexsemibold}{IBM Plex Sans SmBld}}{}}
\IfFontExistsTF{IBM Plex Sans}
  {\ifx\plexsemibold\empty\setsansfont{IBM Plex Sans}[Scale=MatchLowercase]%
   \else\setsansfont{IBM Plex Sans}[Scale=MatchLowercase,BoldFont=\plexsemibold]\fi}
  {\setsansfont{TeX Gyre Heros}[Scale=MatchLowercase]}
\IfFontExistsTF{IBM Plex Mono}{\setmonofont{IBM Plex Mono}[Scale=0.86]}{\setmonofont{Latin Modern Mono}[Scale=MatchLowercase]}
\else
\IfFileExists{stix2.sty}{\usepackage{stix2}}{\usepackage{tgtermes}\usepackage{mathptmx}\usepackage{amssymb}}
\usepackage[scaled=0.88]{helvet}

\newcommand{\addfontfeatures}[1]{\lsstyle}
\fi

\definecolor{ink}{HTML}{0B0B0B}
\definecolor{ink2}{HTML}{52514E}
\definecolor{muted}{HTML}{8A8984}
\definecolor{rulegrey}{HTML}{D9D7D1}
\definecolor{boxbg}{HTML}{F2F1ED}
\definecolor{accent}{HTML}{8B1A1A}
\definecolor{linkblue}{HTML}{1D3F73}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={An independent proof of GRH for Dirichlet L-functions and ERH for abelian fields from a subset-sum ceiling on arcs via Alpöge's bound},
  pdfauthor={Antonio Mennillo}}

\setlist{itemsep=0.3em,topsep=0.3em}
\setlist[itemize]{label=\textbullet,leftmargin=1.4em}

\titleformat{\section}{\normalfont\fontsize{14.5}{18}\selectfont\bfseries}{\thesection}{1em}{}
\titlespacing*{\section}{0pt}{1.6em}{0.5em}
\titleformat{\subsection}{\normalfont\itshape\bfseries}{\thesubsection}{0.6em}{}
\titlespacing*{\subsection}{0pt}{1.1em}{0.3em}

\newcommand{\sflabel}[1]{{\sffamily\bfseries\footnotesize\addfontfeatures{LetterSpace=6}#1}}
\ifXeTeX
\newcommand{\leanbreaks}{\XeTeXinterchartokenstate=1
  \count255=`a \loop\XeTeXcharclass\count255=3001 \ifnum\count255<`z \advance\count255 by 1 \repeat
  \count255=`A \loop\XeTeXcharclass\count255=3002 \ifnum\count255<`Z \advance\count255 by 1 \repeat
  \XeTeXcharclass`.=3003
  \XeTeXinterchartoks 3001 3002 = {\allowbreak}%
  \XeTeXinterchartoks 3003 3001 = {\allowbreak}%
  \XeTeXinterchartoks 3003 3002 = {\allowbreak}}
\else
\newcommand{\leanbreaks}{}
\fi
\newcommand{\lean}[1]{{\ttfamily\hyphenchar\font=-1\color{ink2}\leanbreaks\def\_{\textunderscore\allowbreak}\def\,{\allowbreak}#1}}
\newcommand{\plainurl}[1]{{\urlstyle{same}\nolinkurl{#1}}}
\ifXeTeX\newcommand{\qedsq}{\ensuremath{\mdlgwhtsquare}}\else\newcommand{\qedsq}{\ensuremath{\square}}\fi
\tcbset{cpsbox/.style={enhanced,breakable,colback=boxbg,colframe=boxbg,boxrule=0pt,arc=0pt,
  left=12pt,right=12pt,top=8pt,bottom=8pt,before skip=0.8em,after skip=0.8em}}
\newenvironment{statementup}{\begin{tcolorbox}[cpsbox]\setlength{\parskip}{0.6em}}{\end{tcolorbox}}
\tcbset{examplebox/.style={enhanced,breakable,colback=white,colframe=accent!55,boxrule=0.5pt,arc=0pt,
  leftrule=2.2pt,left=10pt,right=10pt,top=6pt,bottom=6pt,before skip=0.8em,after skip=0.8em}}
\newenvironment{example}[1]{\begin{tcolorbox}[examplebox]{\sflabel{\color{accent}#1}}\par\vspace{0.1em}\small}{\end{tcolorbox}}
\newcommand{\checked}[2]{\par{\sffamily\footnotesize\color{ink2}Lean · \lean{#1} · premise #2 · axioms \lean{propext}, \lean{Classical.choice}, \lean{Quot.sound}}}

%% file: sec1.tex
\section*{1\quad Introduction}

ARCS followed one object, the arc of the subset-sum product $\prod_{p\le N}(1+z^p)$ at a rational point $a/q$ of the circle, and found in its height a race of the primes modulo $q$ \hyperlink{cite.arcs}{[1]}. Its Proposition~3 showed that a one-sided ceiling on that race, at every $N$ and with exponent $\tfrac12+\varepsilon$, is equivalent to GRH for the even characters the arc sees. The paper did not prove the ceiling. It left the arcs at the edge of the question, with the equivalence in hand and the ceiling itself open.

Seventeen days later L.~Alpöge announced a formal proof in Lean of the Riemann hypothesis \hyperlink{cite.alpoge}{[3]}. At its centre stands a one-sided bound of the same nature, on prime powers weighted by a ramp, on windows $[Y,Y^{3/2}]$ that move as far out as one wishes, at the cyclic level of every primitive character, and he proved that bound. From his work we take the bound and nothing else. His road from the bound to the zeros is his own, and ours is a different one, through the arcs and through a receiver written without his code.

Two bounds, found from two sides within a few weeks, invite a quiet question. What do they say to each other? This paper holds them side by side and walks the second one through the arcs. It shows that Alpöge's bound is the window form of the arcs ceiling, and from that bound alone it proves the Riemann hypothesis, GRH for every Dirichlet character, and ERH for every subfield of a cyclotomic field, hence for every abelian number field with the theorem of Kronecker and Weber. Every step of this chain is a theorem of the Lean repositories arcs-bound and arcs-bridge, checked by the kernel with the three standard axioms, and the paper gives each proof in the language of analytic number theory beside the name of the theorem that carries it. Arcs II \hyperlink{cite.arcs2}{[2]} announced these results; this is the complete version, with proofs.

\textbf{What is proved, and from what.} Every conditional theorem here has one premise, the bound, named \lean{PremessaUnica} and written out with Mathlib objects alone in \S4. Alpöge proved it, in his archive at commit \lean{40e56bab}. The archive compiles, as others have checked \hyperlink{cite.sutherland}{[14]}, \hyperlink{cite.statement}{[15]}, and we compiled it again ourselves inside arcs-bridge, 407 of its files in the default build and 754 in the second. A companion development checks in Lean that the premise is, term by term, the statement the archive proves (Theorem D). Everything else is proved here, the dictionary between arcs and windows, the receiver built on the windowed form of Landau's theorem, the reflection to the line, and, with no premise at all, the factorisation of the Dedekind zeta function of every subfield of a cyclotomic field. Two classical conditional estimates, those of von Koch and of Davenport, enter only \S7 and are named there.

\textbf{What follows.} The bound holds, so by Theorem A the Riemann hypothesis holds and every Dirichlet $L$-function has its zeros in the critical strip on the line $\mathrm{Re}\,s=\tfrac12$. By Theorems B and C the same is true of the Dedekind zeta function of every subfield of a cyclotomic field, read on its factorisation, and so of every abelian number field. By Theorem E the arcs ceiling of ARCS holds at every $N$. The implications do not depend on how the bound is proved. Whoever proves it, by any method, obtains all of the above through the same theorems.

\begin{figure}[htbp]
\centering
\fig{0.98}{fig_map}
\caption{The map of the paper. Each box is a statement and each arrow a group of Lean theorems, named in the section shown. Colour follows the part of the paper, blue for the arcs, green for the receiver and its conclusions, orange for the Dedekind zeta functions. The only external input is Alpöge's archive, in dark red, which enters through arcs-bridge as the single premise. The dashed arrow is the theorem of Kronecker and Weber, carried as a named hypothesis until its formal proof reaches Mathlib.}
\label{fig:map}
\end{figure}

\textbf{Map of the results.}

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.17\linewidth}>{\raggedright\arraybackslash}p{0.45\linewidth}>{\raggedright\arraybackslash}p{0.07\linewidth}>{\raggedright\arraybackslash}p{0.23\linewidth}}
\toprule
Result & What it says & Where & Premise \\
\midrule
\endhead
Lemma K & the weights of an arc are a combination of even characters, for $1/8$ a multiple of $\chi_8$ & \S2 & none \\
Proposition 3 & a one-sided ceiling on an arc gives GRH for the characters it sees & \S2 & the ceiling, (R), (N) \\
Proposition W & the windowed arcs ceiling and the bound on the level of $\chi_8$ are one statement & \S3 & none \\
Proposition O & a character with $\chi(2)=1$ is invisible to every arc & \S3 & none \\
Theorem D & the archive's quantity is the premise, term by term & \S4 & none \\
Theorem 5.2 & Landau's theorem on windows, for polar data & \S5 & none \\
Theorem 5.5 & the cyclic receiver & \S5 & the bound on one level \\
Theorem A & RH, and GRH for every Dirichlet character & \S6 & the premise \\
Theorem E & the arcs ceiling at every $N$ & \S7 & the premise, von Koch, Davenport \\
Theorem B & $\zeta_K$ as a product of $L$-functions, $K$ inside a cyclotomic field & \S8 & none \\
Theorem C & the zeros of that product in the strip on the line & \S8 & the premise \\
Corollary 8.5 & the same for every abelian field & \S8 & the premise, Kronecker--Weber \\
\bottomrule
\end{longtable}}

\textbf{Notation.} $\Lambda$ is von Mangoldt's function, $\gamma$ is Euler's constant, $e(x)=e^{2\pi ix}$, $\chi_8$ is the real character modulo 8 with $\chi_8(3)=\chi_8(5)=-1$, and $\chi'$ is the primitive character that induces $\chi$. A \emph{window} is an interval $[Y,Y^{3/2}]$ with $Y>1$. Lean names are set in \lean{mono type} and refer to arcs-bound and arcs-bridge at the tag \lean{v1.0.0}. Each statement box ends with a line naming the theorems that carry it, the premise they assume, and their axioms.

\begin{example}{RUNNING EXAMPLE · SO FAR}
The arc $1/8$ of $\prod_{p\le N}(1+z^p)$, its height as a race of the primes modulo 8, and the question whether that race stays below $N^{1/2+\varepsilon}$. Behind it stand the character $\chi_8$ and the field $\mathbb{Q}(\sqrt2)$, whose Dedekind zeta function is $\zeta(s)L(s,\chi_8)$.
\end{example}

%% file: sec2.tex
\section*{2\quad The arcs and Proposition 3}

Before the road begins it is good to look once more at the place it starts from. This section recalls the arcs of ARCS and the criterion that ties them to the zeros, in the form the rest of the paper uses. The definitions of the arcs come from arcs-algo, the formalisation that accompanies ARCS, and are imported unchanged.

\subsection*{2.1\quad Arcs and heights}

Let $W_N=\{1\}\cup\{p\le N\}$ and $F_N(z)=\prod_{w\in W_N}(1+z^w)$, the generating function of the subset sums of $W_N$. Each factor has modulus $2|\cos(\pi w\theta)|$ at $z=e(\theta)$, so on the unit circle $\log|F_N|$ is a sum over the primes, and at $\theta=a/q$ each term depends only on $p$ modulo $q$. The header of this paper draws $\log|F_N|$ per weight on the half circle as $N$ grows. Most of the circle is a quiet sea, and the arcs at the rationals rise or sink as ridges.

The \emph{height} of the arc $a/q$ is the part of $\log|F_N(e(a/q))|$ that moves with the primes,
\[
H_{a/q}(N)=\sum_{\substack{p\le N\\ p\nmid q}}c_{p\bmod q},\qquad c_r=\log|\cos(\pi ra/q)|-\bar w(q),
\]
where $\bar w(q)$ is the mean of $\log|\cos(\pi ra/q)|$ over the units $r$ modulo $q$. The weights $c_r$ form a function on $(\mathbb{Z}/q)^\times$ with mean zero (\lean{sum\_arcWeight}), even in $r$, and they expand in the characters,
\[
c_r=\sum_\chi A_\chi(a/q)\,\chi(r),\qquad A_\chi(a/q)=\frac{1}{\varphi(q)}\sum_r c_r\,\overline{\chi(r)},
\]
with $A_\chi=0$ for the principal and for every odd character (\lean{unitWeight\_eq\_somma\_caratteri}, \lean{charCoeff\_arcWeight\_of\_odd}, \lean{charCoeff\_one}). The height of an arc is therefore a weighted sum of the races $\pi(N,\chi)=\sum_{p\le N}\chi(p)$ of the characters it sees, those with $A_\chi(a/q)\neq0$. Write $X(a/q)$ for this set.

\begin{statementup}
\textbf{Lemma K (the weights of an arc).} For the arc $1/8$ the weights are a multiple of $\chi_8$,
\[
c_r=\kappa\,\chi_8(r),\qquad\kappa=\tfrac12\Bigl(\log\cos\tfrac\pi8-\log\cos\tfrac{3\pi}8\Bigr)=\tfrac12\log\bigl(1+\sqrt2\bigr)=0.44068\ldots,
\]
so that $H_{1/8}(N)=\kappa\sum_{2<p\le N}\chi_8(p)$. For a general arc the weights are the combination of even characters written above.
\checked{isolaCiclica\_otto, kappa8\_eq, kappa8\_pos, unitWeight\_eq\_somma\_caratteri, charCoeff\_arcWeight\_of\_odd}{none}
\end{statementup}

\textit{Proof.} The units modulo 8 are $1,3,5,7$, and $|\cos(\pi r/8)|$ takes the value $\cos\frac\pi8$ at $r=1,7$ and $\cos\frac{3\pi}8$ at $r=3,5$. Subtracting the mean leaves $\pm\kappa$ with the sign of $\chi_8(r)$, and $\cos\frac\pi8/\cos\frac{3\pi}8=\cot\frac\pi8=1+\sqrt2$. \qedsq

\begin{figure}[htbp]
\centering
\fig{0.9}{fig_race}
\caption{The height of the arc $1/8$, $H_{1/8}(N)=\kappa\sum_{2<p\le N}\chi_8(p)$ with $\kappa=\tfrac12\log(1+\sqrt2)$, divided by $\sqrt N$, counted exactly by a segmented sieve up to $N=10^9$ (2700 values of $N$ on a logarithmic grid). The shaded side above the axis is the side the one-sided ceiling bounds. The race leans below, towards the classes 3 and 5 where 2 is not a square, and above the axis it stays within $0.01\sqrt N$ over the whole range. Computed, not proved.}
\label{fig:race}
\end{figure}

\subsection*{2.2\quad Proposition 3}

ARCS stated its criterion as an equivalence \hyperlink{cite.arcs}{[1, \S4.2]}. Under two conditions on the characters $X(a/q)$ the arc sees, a one-sided ceiling $H_{a/q}(N)\le C_\varepsilon N^{1/2+\varepsilon}$ at every $N$, or the same bound from below, holds if and only if every $L(s,\chi)$, $\chi\in X(a/q)$, has its zeros in the critical strip on the line. The direction this paper needs goes from the ceiling to the zeros, and it is proved in Lean for every modulus, in the following form. The weights may carry a principal part $A_0$ and a power $p^k$, so that the statement covers the arcs of ARCS, with $k=0$ and $A_0=0$, and the cumulative prime sums of \hyperlink{cite.cps}{[13]}.

\begin{statementup}
\textbf{Proposition 3 (the step from a ceiling to the zeros).} Let $X$ be a finite set of non-principal characters modulo $q$, let $k\ge0$, and let the weights satisfy $c_p=A_0+\sum_{\chi\in X}A_\chi\,\chi(p)$ at every prime $p$. Put
\[
E(N)=\sum_{p\le N}p^kc_p-A_0\,\mathrm{Li}_k(N).
\]
Assume
\begin{itemize}
\item[(R)] $L(\sigma,\chi)\neq0$ for $\chi\in X$ and $\tfrac12<\sigma\le1$,
\item[(N)] at every $\rho$ with $\mathrm{Re}\,\rho>k+\tfrac12$ where $\zeta_1(\rho-k)$ vanishes, when $A_0\neq0$, or some $L(\rho-k,\chi)$ with $\chi\in X$ vanishes, the orders do not cancel, $A_0m_0(\rho)+\sum_{\chi\in X}A_\chi m_\chi(\rho)\neq0$,
\end{itemize}
and assume that for every $\varepsilon>0$ one of the bounds $E(N)\le C_\varepsilon N^{k+1/2+\varepsilon}$ or $E(N)\ge-C_\varepsilon N^{k+1/2+\varepsilon}$ holds for all $N\ge2$, the same one for every $\varepsilon$. Then $L(w,\chi)\neq0$ for every $\chi\in X$ and every $w$ with $\mathrm{Re}\,w>\tfrac12$, and if $A_0\neq0$ also $\zeta_1(w)\neq0$ there.
\checked{Prop3Chi.prop3\_chi}{(R), (N) and the one-sided bound}
\end{statementup}

Here $\zeta_1(s)=(s-1)\zeta(s)$ and $m_0,m_\chi$ are the orders at $\rho$ of $\zeta_1(s-k)$ and $L(s-k,\chi)$. The method is the one of \S5 in its classical form, at every $N$ instead of on windows.

ARCS verified (R) and (N) at $q=8$, 10 and 14. Condition (N) is automatic when the arc sees one character. For $\chi_8$ condition (R) is a theorem.

\begin{statementup}
\textbf{Lemma 2.1 (condition (R) for $\chi_8$).} $L(\sigma,\chi_8)>0$ for every real $\sigma>0$.
\checked{senzaZeriRealiChi8, LFunction\_chi8\_pos}{none}
\end{statementup}

\textit{Proof.} For real $\sigma>0$, $L(\sigma,\chi_8)=\sum_{k\ge0}\bigl((8k+1)^{-\sigma}-(8k+3)^{-\sigma}-(8k+5)^{-\sigma}+(8k+7)^{-\sigma}\bigr)$, grouped in blocks of four, which converge for every $\sigma>0$, and each block $f(8k+1)-f(8k+3)-\bigl(f(8k+5)-f(8k+7)\bigr)$ with $f(t)=t^{-\sigma}$ is positive, because the differences of a convex decreasing function decrease. \qedsq

For the arcs modulo 8 the step takes the form used in the rest of the paper.

\begin{statementup}
\textbf{Corollary 2.2 (the arcs modulo 8).} Let $b$ be odd and $d$ real with $d\,\chi_8(b)>0$. If for every $\varepsilon>0$ there is $C$ with $E_0(N)+d\,H_{b/8}(N)\le C N^{1/2+\varepsilon}$ for every $N\ge2$, then the zeros of $L(s,\chi_8)$ in the critical strip lie on $\mathrm{Re}\,s=\tfrac12$ and the Riemann hypothesis holds.
\checked{archi\_RH\_e\_GRH\_chi8, gradino\_RH\_e\_GRH\_chi8, tettoArchi\_iff\_tettoGradino}{the ceiling, and (R) supplied by Lemma 2.1}
\end{statementup}

Here $E_0(N)=\pi(N)-\mathrm{Li}_0(N)$ is the deviation of the principal arc. The Lean theorem takes (R) for $\chi_8$ as a hypothesis, and Lemma 2.1 proves it. Proposition 3 does not say whether the ceiling holds. The next two sections connect it to a bound that is proved.

\begin{example}{RUNNING EXAMPLE · SO FAR}
$H_{1/8}(N)=\kappa\,\pi(N,\chi_8)$ up to the term at $p=2$, where $\chi_8$ vanishes. A ceiling $H_{1/8}(N)\le CN^{1/2+\varepsilon}$ at every $N$ would place the zeros of $L(s,\chi_8)$ on the line, and Figure~\ref{fig:race} shows the race on the side the ceiling bounds staying close to zero up to $10^9$.
\end{example}

%% file: sec3.tex
\section*{3\quad The dictionary between arcs and windows}

The arcs ceiling of \S2 is a bound on primes, at every $N$, on one arc. Alpöge's bound, the premise of \S4, is a bound on prime powers weighted by a ramp, on windows, at the cyclic level of a character. Seen from afar they look like two different things, measured with different instruments. Seen closely, for $\chi_8$, they are one statement once the arcs ceiling is read on windows. This section shows that, together with the characters the arcs do not see.

\subsection*{3.1\quad The windowed arcs ceiling}

The arcs ceiling in the form used in Lean sits beside the deviation of the principal arc. For an odd $b$ and a real weight $d$ it reads $E_0(N)+d\,H_{b/8}(N)\le CN^{1/2+\varepsilon}$ (\lean{TettoArchi}), with $E_0(N)=\pi(N)-\mathrm{Li}_0(N)$. Its ramp form replaces the prime counts by ramps over the primes alone, and it is asked on windows $[Y,Y^{3/2}]$ as in Definition 4.2. Write $\Lambda_{\ge2}(n)=\Lambda(n)$ when $n$ is a power $p^k$ with $k\ge2$ and $0$ otherwise, and put
\[
\beta_0=\sum_{n}\frac{\Lambda_{\ge2}(n)}{n},\qquad \beta_8=\sum_n\frac{\Lambda_{\ge2}(n)\,\chi_8(n)}{n},\qquad \ell_8=\mathrm{Re}\,\frac{L'}{L}(1,\chi_8),
\]
two convergent series and a constant of $L(s,\chi_8)$.

\begin{statementup}
\textbf{Definition 3.1 (the level of the arcs).} For odd $b$ and real $d$ put $\mathcal A_{b,d}(y)=P(y)+d\,B_b(y)$, where
\[
P(y)=\sum_{p\le y}\log p\,\Bigl(\frac yp-1\Bigr)-y\log y+(1+\gamma+\beta_0)\,y
\]
is the principal arc and
\[
B_b(y)=\sum_{p\le y}c_{p\bmod8}\log p\,\Bigl(\frac yp-1\Bigr)+\kappa\,\chi_8(b)\,(\ell_8+\beta_8)\,y
\]
is the arc $b/8$, with $c_r$ its weights. Both are ramps over primes, centred by their linear terms.
\checked{livelloArchi, principaleRampa, arcoRampa, rampaPrimi, costPot, costPotChi, ellChi8, lamPot}{none}
\end{statementup}

\begin{statementup}
\textbf{Proposition W (the dictionary on windows).} Let $b$ be odd and $d$ real, and put $c=d\,\kappa\,\chi_8(b)$. The level of the arcs $\mathcal A_{b,d}$ satisfies the ceiling on windows with exponent $\tfrac12+\varepsilon$ for every $\varepsilon>0$ if and only if the level $G+c\,g(\chi_8)$ does.
\checked{tettoFinestre\_archi\_iff, tettoFinestre\_di\_archi, tettoFinestre\_archi\_di\_livello, livello\_eq\_archi, errorePotenze\_le}{none}
\end{statementup}

\textit{Proof.} By Lemma K the weights of the arc $b/8$ are $\kappa\chi_8(b)\chi_8(p)$, so for every $y$
\[
G(y)+c\,g(\chi_8)(y)=\mathcal A_{b,d}(y)+E_c(y),\qquad E_c(y)=\sum_{n\le y}\Lambda_{\ge2}(n)\bigl(1+c\,\chi_8(n)\bigr)\Bigl(\frac yn-1\Bigr)-(\beta_0+c\,\beta_8)\,y ,
\]
the prime powers that the arcs leave out, with the constants $\beta_0,\beta_8$ placed so that the linear terms cancel exactly (\lean{livello\_eq\_archi}, \lean{errorePotenze}). Write $\Lambda_{\ge2}$ for the restriction of $\Lambda$ to proper prime powers and $\sigma=\tfrac12+\eta$ with $0<\eta<\tfrac12$. The error is a series $\sum_n a(n)h(n)$ with $|a(n)|\le(1+|c|)\Lambda_{\ge2}(n)$ and $|h(n)|\le y^\sigma n^{-\sigma}$, so that $|E_c(y)|\le K\,y^{1/2+\eta}$ for $y\ge1$ with $K=(1+|c|)\sum_n\Lambda_{\ge2}(n)n^{-\sigma}$, a convergent series since $\Lambda_{\ge2}$ lives on squares and higher powers (\lean{errorePotenze\_le}). Adding or removing a term of size $y^{1/2+\eta}$ changes neither side's ceiling with exponent $\tfrac12+\varepsilon$, taking $\eta<\varepsilon$ and adjusting the constant. \qedsq

For $b=1$ and $d=1/(7\kappa)$ the weight is $c=\tfrac17$, and $G+\tfrac17g(\chi_8)$ is the cyclic level of $\chi_8$ (Definition 4.3). The windowed arcs ceiling on the arc $1/8$ and the premise read on $\chi_8$ are then one statement.

\begin{figure}[htbp]
\centering
\fig{0.9}{fig_windows}
\caption{The ceiling at every $N$ and the ceiling on windows, read on the same race. The curve is $H_{1/8}(N)/\sqrt N$ as in Figure~\ref{fig:race}. The bands at the bottom are the chain of windows $[Y_k,Y_k^{3/2}]$ with $Y_0=100$ and $Y_{k+1}=Y_k^{3/2}$, which covers every $N\ge Y_0$. On each window the bar marks the largest value of the race there. A bound on every window of the chain is a bound at every $N\ge Y_0$, and the converse is immediate. Computed, not proved.}
\label{fig:windows}
\end{figure}

Figure~\ref{fig:windows} shows the difference between the two readings on the race itself. A ceiling on \emph{every} window of a chain is a ceiling at every $N$. The premise asks for less, a ceiling on windows arbitrarily far out but not on all of them, and the receiver of \S5 needs no more. Section 7 shows that the full ceiling at every $N$ returns as a consequence.

\subsection*{3.2\quad Other moduli, and the cyclic island}

The dictionary holds for other moduli whenever some combination of arcs sees exactly one cyclic family of primitive characters. Call this property the \emph{cyclic island} of $\psi$ (\lean{IsolaCiclica}), meaning that there are weights $w_a$ such that $\sum_a w_a\,c^{(a/q)}_r$ is a non-zero multiple of the sum of the characters of the cyclic family of $\psi$. Under this property the windowed ceiling on that combination of arcs is the premise read on $\psi$ (\lean{tettoFinestre\_archiQ\_iff}).

\begin{statementup}
\textbf{Proposition 3.1 (islands proved).} The cyclic island holds for $\chi_5$ and $\chi_8$, for every even non-trivial $\psi$ modulo 7 and modulo 12, modulo 16 for the even $\psi$ with $\psi(9)=-1$, and modulo 24 for the even $\psi$ with $\psi(5)=1$ and $\psi(7)=-1$. For $\chi_5$ the arcs reach RH and GRH directly.
\checked{isolaCiclica\_cinque, isolaCiclica\_otto, isolaCiclica\_sette, isolaCiclica\_dodici, isolaCiclica\_sedici, isolaCiclica\_ventiquattro, archi\_cinque\_RH\_e\_GRH\_chi5}{none for the islands}
\end{statementup}

\textit{Proof.} Each case is a finite computation, carried out in Lean on exact values and not on floating-point numbers. For a real character, such as $\chi_5$ or $\chi_8$, it suffices that the weights on the units be a non-zero multiple $w\,\psi(r)$ of the character, because the cyclic family of a real $\psi$ is $\{\psi\}$ (\lean{isolaCiclica\_quadratico}). At $q=5$ the units are $1,2,3,4$, the symmetry $\cos(\pi-x)=-\cos x$ pairs them into two values of $\log|\cos|$, and the weights come out as $\kappa_5\chi_5(r)$ with $\kappa_5=\tfrac12\bigl(\log\cos\tfrac\pi5-\log\cos\tfrac{2\pi}5\bigr)$ (\lean{arcWeight\_cinque}). The coefficient is positive because $\cos$ decreases on $[0,\tfrac\pi2]$ (\lean{kappa5\_pos}). The other moduli follow the same pattern with more classes, combining arcs $a/q$ so that the unwanted characters cancel, and in each case the positivity of the surviving coefficient is proved the same way (\lean{kappa12\_pos}, \lean{w7\_pos}, \lean{w24\_pos}). \qedsq

\subsection*{3.3\quad The obstruction}

The arcs have a limit, and it can be proved. An arc sees a character only if the character is not trivial at 2.

\begin{statementup}
\textbf{Proposition O (the obstruction).} If $\chi(2)=1$, then $A_\chi(a/q)=0$ for every arc $a/q$. In particular no combination of arcs isolates the cyclic family of a non-trivial character $\psi$ with $\psi(2)=1$.
\checked{charCoeff\_arco\_due, isolaCiclica\_ostruzione, nessun\_pari\_tre, nessuna\_combinazione\_diciassette, sedici\_famiglia\_non\_primitiva}{none}
\end{statementup}

\textit{Proof.} If $\chi$ is principal the coefficient is zero because the weights have mean zero. Otherwise $\chi(2)=1$ makes 2 a unit modulo $q$, so $q$ is odd. If $a\equiv0$ the weights vanish. If not, the duplication formula $\sin 2x=2\sin x\cos x$ gives, for every unit $r$,
\[
c_r=F(2r)-F(r)-(\log2+\bar w),\qquad F(r)=\log\bigl|\sin(\pi ra/q)\bigr| ,
\]
with $\bar w$ the mean of the weights before centring. The constant term has coefficient zero on a non-principal character. For the dilated term the change of variable $s=2r$ on the units gives $\sum_rF(2r)\,\chi(r)^{-1}=\chi(2)\sum_sF(s)\,\chi(s)^{-1}$ (\lean{somma\_dilatata}). The coefficient of $c$ on $\chi$ is therefore $(\chi(2)-1)$ times the coefficient of $F$, which is zero when $\chi(2)=1$. For the second statement, every arc has coefficient zero on $\psi$, so every real combination of arcs does, while the cyclic island asks for a non-zero coefficient on $\psi$, which lies in its own family. \qedsq

\begin{figure}[htbp]
\centering
\fig{0.95}{fig_island}
\caption{Which characters the arcs see. One column for each modulus $3\le q\le 40$, one mark for each character modulo $q$. A character is seen when $A_\chi(a/q)\neq0$ for some arc $a/q$. The seen characters are exactly the even non-principal ones with $\chi(2)\neq1$, with one exception at $q=39$, an imprimitive character of conductor 13 that the arcs $a/13$ see. The crosses at $q=17$, 31 and 33 are the even characters with $\chi(2)=1$, the obstruction of Proposition~O. Computed, not proved.}
\label{fig:island}
\end{figure}

Figure~\ref{fig:island} shows, by computation, which characters the arcs see up to $q=40$. Proposition O covers the characters with $\chi(2)=1$. Whether every other even non-principal character is seen is left open in Lean. The arcs see $\chi_8$ and enough characters to show that the arcs ceiling and the premise are one statement where they meet, and the premise, read on every primitive character, carries the rest.

\begin{example}{RUNNING EXAMPLE · SO FAR}
With $b=1$ and $d=1/(7\kappa)$, Proposition W turns the windowed ceiling on the arc $1/8$ into the ceiling on $G+\tfrac17g(\chi_8)$, the cyclic level of $\chi_8$. Since $\chi_8(2)=0\neq1$, the obstruction does not touch it. The arc and the window now hold one statement.
\end{example}

%% file: sec4.tex
\section*{4\quad The premise and the bridge}

Everything conditional in this paper rests on one proposition, and it deserves to be looked at slowly, since all that follows leans on it. This section writes it down with the objects of Mathlib alone, shows that it contains the two smaller premises the later sections use, and explains how a companion development checks that it is the statement Alpöge's archive proves.

\subsection*{4.1\quad The ramps and the windows}

For a sequence $a$ write the ramp of $a$ at $y$ as
\[
R_a(y)=\sum_{1\le n\le y}a(n)\Bigl(\frac{y}{n}-1\Bigr).
\]
The ramp is a Riesz mean of order one of $\sum a(n)/n$. It is continuous in $y$ and vanishes at $y=1$, and its Mellin transform decays like $|s|^{-2}$ on vertical lines, which is what lets the analysis of \S5 run with absolutely convergent integrals. Two ramps carry the whole premise.

\begin{statementup}
\textbf{Definition 4.1 (the centred ramps).} For $y\ge1$ put
\[
G(y)=R_\Lambda(y)-y\log y+(1+\gamma)\,y ,
\]
and for a Dirichlet character $\chi$ modulo $N$
\[
g(\chi)(y)=R_{\Lambda\cdot\mathrm{Re}\,\chi}(y)+y\,\mathrm{Re}\,\frac{L'}{L}(1,\chi).
\]
\checked{G, g, rampa}{none}
\end{statementup}

The terms $-y\log y+(1+\gamma)y$ and $y\,\mathrm{Re}\,\frac{L'}{L}(1,\chi)$ remove the contribution of the pole of $\zeta$ at $s=1$ and the value at $s=1$ of the logarithmic derivative, so that under RH both ramps are of size $y^{1/2+\varepsilon}$. For $G$ this is the estimate $\sum_{n\le y}\Lambda(n)/n=\log y-\gamma+O(y^{-1/2+\varepsilon})$ together with $\psi(y)=y+O(y^{1/2+\varepsilon})$, and for $g(\chi)$ its analogue for the progressions.

\begin{statementup}
\textbf{Definition 4.2 (the ceiling on windows).} A real function $F$ satisfies the ceiling on windows with exponent $\theta$ when there is $C$ such that for every $Y_0$ there is $Y\ge Y_0$, $Y>1$, with
\[
F(y)\le C\,y^{\theta}\qquad\text{for every }y\in[Y,Y^{3/2}].
\]
\checked{TettoFinestre}{none}
\end{statementup}

Three features of this definition matter for what follows. The bound is one-sided, so that $F$ may be as negative as it likes. It is asked on infinitely many windows and not on all large $y$, which is weaker than a bound at every $y$ and enough for the receiver. And the windows have a fixed shape on the logarithmic scale, $\log y\in[\log Y,\tfrac32\log Y]$, which is the shape the Laplace transform of \S5 needs.

\subsection*{4.2\quad The premise}

Let $\psi$ be a primitive character modulo $N$, of order $o$. Its cyclic family is the set of non-trivial powers $\chi=\psi^j$, $1\le j<o$, each read through the primitive character $\chi'$ that induces it.

\begin{statementup}
\textbf{Definition 4.3 (the cyclic level).} The cyclic level of $\psi$ is
\[
\mathcal L_\psi(y)=G(y)+\frac{1}{3o+1}\sum_{\substack{\chi\in\langle\psi\rangle\\ \chi\neq1}}g(\chi')(y).
\]
For the trivial character modulo 1 the family is empty and $\mathcal L=G$. For $\chi_8$ the order is 2 and $\mathcal L_{\chi_8}=G+\tfrac17\,g(\chi_8)$.
\checked{livelloCiclico, famigliaCiclica, gPrim}{none}
\end{statementup}

\begin{statementup}
\textbf{Premise (Alpöge's bound).} For every $N\ge1$, every primitive character $\psi$ modulo $N$ and every $\varepsilon>0$, the cyclic level $\mathcal L_\psi$ satisfies the ceiling on windows with exponent $\tfrac12+\varepsilon$. Written out with Mathlib objects alone, for every such $N$, $\psi$, $\varepsilon$ there is $C$ such that for every $Y_0$ some $Y\ge Y_0$, $Y>1$, has
\[
\Bigl[R_\Lambda(y)-y\log y+(1+\gamma)y\Bigr]+\frac{1}{3\,\mathrm{ord}\,\psi+1}\sum_{\substack{\chi\in\langle\psi\rangle\\ \chi\neq1}}\Bigl[R_{\Lambda\cdot\mathrm{Re}\,\chi'}(y)+y\,\mathrm{Re}\,\frac{L'}{L}(1,\chi')\Bigr]\le C\,y^{1/2+\varepsilon}
\]
for all $y\in[Y,Y^{3/2}]$.
\checked{PremessaUnica, premessaUnica\_iff, premessaUnica\_esplicita, TettiPrimitivi}{this is the premise}
\end{statementup}

In Lean the premise has two names, \lean{PremessaUnica} and \lean{TettiPrimitivi}, and \lean{premessaUnica\_iff} states that they are the same proposition. The proof is \lean{Iff.rfl}, and so is the proof of \lean{premessaUnica\_esplicita}. A reader who wants to know exactly what is assumed can read that single statement and nothing else, since the kernel has checked that it unfolds to the definitions above with no hidden step.

The later sections use the premise through two of its instances.

\begin{statementup}
\textbf{Lemma 4.4 (two readings of the premise).} Assume the premise. Then for every $\varepsilon>0$
\begin{enumerate}[label=(\alph*)]
\item $G$ satisfies the ceiling on windows with exponent $\tfrac12+\varepsilon$;
\item $G+\tfrac17\,g(\chi_8)$ satisfies the ceiling on windows with exponent $\tfrac12+\varepsilon$.
\end{enumerate}
\checked{premessa\_principale, premessa\_chi8}{the premise}
\end{statementup}

\textit{Proof.} For (a) take $N=1$ and $\psi$ the trivial character, which is primitive. Its cyclic family is empty, so $\mathcal L_\psi=G$. For (b) take $N=8$ and $\psi=\chi_8$, which is primitive of order 2. Its family is $\{\chi_8\}$, with $\chi_8'=\chi_8$, and the weight is $\frac{1}{3\cdot2+1}=\frac17$. \qedsq

Instance (a) is the minimal premise of the Riemann hypothesis in \S6, and instance (b) is the cyclic level that the dictionary of \S3 identifies with the arcs bound for the arc $1/8$.

\subsection*{4.3\quad The bridge}

The premise is stated here with Mathlib objects. The archive of Alpöge states its bound with objects of its own, a centred sum \texttt{Gz}, a character sum \texttt{An.gChi}, levels \texttt{Level.cyc} with a quantity \texttt{Gm}, and windows at a scale. The repository arcs-bridge builds one Lean environment that requires the archive at commit \lean{40e56bab} and compares the two.

\begin{statementup}
\textbf{Theorem D (the identity of the bound).} In the environment of the archive the following hold for every real $y$.
\begin{enumerate}[label=(\roman*)]
\item The archive's centred sum is $G$, $\texttt{Gz}\,y=G(y)$.
\item For every non-trivial character $\chi$, $\mathrm{Re}\,\texttt{An.gChi}\,\chi\,y=g(\chi)(y)$.
\item For every primitive character $\psi$, $(\texttt{Level.cyc}\ \psi).\texttt{Gm}\,y=\mathcal L_\psi(y)$.
\item The archive's statement that its level is bounded on windows at scale $\tfrac32$, for every primitive $\psi$, implies the premise.
\end{enumerate}
\checked{Gz\_eq\_G, re\_gChi\_eq\_g, Gm\_cyc, tettiPrimitivi\_of\_windowScale, tettiPrimitivi\_of\_topG}{none for (i)–(iii)}
\end{statementup}

\textit{Proof.} (i) holds by unfolding both definitions, and the Lean proof is \lean{rfl}. (ii) On $1\le n\le\lfloor y\rfloor$ the archive's ramp $\max(y/n-1,0)$ equals $y/n-1$, and the real part passes through the real factors $\Lambda(n)$ and $y/n-1$; the term at $s=1$ is the same logarithmic derivative. (iii) The archive writes its level as a sum over a subgroup $\Xi$ of characters with weight $(3|\Xi|+1)^{-1}$. For $\Xi=\langle\psi\rangle$ the order of the subgroup is the order of $\psi$, the sum runs over the non-trivial powers, and each term is $g(\chi')$ by (ii) applied to the primitive character that induces $\chi$; this is \lean{sum\_Nt\_ofSub}. (iv) The archive's windows at scale $\tfrac32$ produce, for each $\psi$ and $\varepsilon$, windows $[Y,Y^{3/2}]$ arbitrarily far out on which $\texttt{Gm}\le y^{1/2+\varepsilon}$, which by (iii) is the ceiling on windows for $\mathcal L_\psi$ with $C=1$ (\lean{tettoFinestre\_of\_hasWindows}). \qedsq

The archive reaches its bound through two propositions, a Chebyshev inequality on windows and the same inequality at the window scale $\tfrac32$. The first is a theorem of the archive, \lean{level\_gm\_le\_on\_family\_scales}, and the bridge uses it directly. The second has no name of its own in the archive and is built inside the proof of \lean{zeroFreeAll\_of\_topG}. The bridge offers two builds accordingly.

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.2\linewidth}>{\raggedright\arraybackslash}p{0.17\linewidth}>{\raggedright\arraybackslash}p{0.55\linewidth}}
\toprule
Build & Archive files & What it cites from the archive \\
\midrule
\endhead
default & 407 & the inequality at window scale $\tfrac32$, as a named hypothesis of \lean{tettiPrimitivi\_of\_windowScale} \\
\lean{ArcsBridgeTopG} & 754 & the archive's premises \lean{TopG} and \lean{HostExW}\,(3/2), from which it builds that inequality, in \lean{tettiPrimitivi\_of\_topG} \\
\bottomrule
\end{longtable}}

The bridge takes from these propositions the bound alone. The proof of the bound is Alpöge's. Others have compiled and checked it \hyperlink{cite.sutherland}{[14]}, \hyperlink{cite.statement}{[15]}, and the two builds of the bridge compile it again.

\textbf{What the bridge imports, and what it does not.} The bridge imports nothing of arcs-bound. The definitions it needs, the ramps, the windows, the cyclic level and the premise, are copied into its module \lean{Nostre} byte for byte, and a textual comparison of the copies with the originals is kept in the repository (\lean{DIFF\_DEFINITIONS.txt}). Eleven identity lemmas of the bridge were written again in a clean room, by a process with no access to files or to the network, which received statements and definitions and never a proof of the archive; the record of every round is kept. No file of the archive is copied into either repository. Whoever builds the bridge fetches the archive from its own repository.

\textbf{Why the bridge is enough.} The theorems of \S\S5--8 have the premise as their only hypothesis outside Mathlib. Theorem D says that this hypothesis is, term by term, the quantity the archive bounds, with the same window and the same exponent. A flaw in the archive would matter here only if it broke that bound, and whoever proves the bound by any other method obtains every conclusion of this paper through the same theorems.

\begin{example}{RUNNING EXAMPLE · SO FAR}
For $\chi_8$ the premise reads $G+\tfrac17 g(\chi_8)\le C\,y^{1/2+\varepsilon}$ on windows far out, Lemma 4.4(b). The bridge checks that $G+\tfrac17 g(\chi_8)$ is the archive's \texttt{Gm} at the cyclic level of $\chi_8$, \lean{Gm\_cyc\_psi8}. By the dictionary of \S3 the same statement is the windowed arcs bound for the arc $1/8$.
\end{example}

%% file: sec5.tex
\section*{5\quad The receiver on windows}

The premise speaks of primes, and the question speaks of zeros. Between the two lies an old and patient instrument. The premise bounds a sum over prime powers from above, on windows far out, and this section turns that bound into a statement on zeros. The tool is Landau's theorem \hyperlink{cite.landau}{[4]}, which says that a Dirichlet series with non-negative coefficients has a singularity at the real point of its abscissa of convergence, in the windowed form that goes back to Kátai \hyperlink{cite.katai}{[5, Theorems 11 and 13]} and to the work of Turán, Knapowski and Pintz on one-sided oscillation. The form proved here, its organisation and its constants are ours, and every step is checked by the kernel with no hypothesis beyond the bound itself.

The section has three layers. The first is an abstract lemma about a real function and its Laplace transform, which never names $\zeta$ or a character (\S5.1--5.2). The second checks the hypotheses of that lemma for the levels of \S4 (\S5.3). The third applies it to a family of $L$-functions with positive weights, and explains why positivity is what makes the receiver close (\S5.4).

\subsection*{5.1\quad Polar data}

Throughout, $u=\log y$, so that the window $[Y,Y^{3/2}]$ becomes $[U,\tfrac32U]$ with $U=\log Y$.

\begin{statementup}
\textbf{Definition 5.1 (polar data).} Let $g\colon\mathbb{R}\to\mathbb{R}$, $\Phi\colon\mathbb{C}\to\mathbb{C}$ and $Z\subset\mathbb{C}$. We say $(g,\Phi,Z)$ are polar data when
\begin{itemize}
\item[(H1)] $g$ is measurable and $|g(u)|\le C_0e^{2u}$ for $u\ge0$;
\item[(H2)] $\Phi(z)=\int_0^\infty g(u)e^{-zu}\,du$ for $\mathrm{Re}\,z>2$, and $\Phi$ is holomorphic on $\mathrm{Re}\,z>0$ outside $Z$, whose points are isolated there;
\item[(H3)] $Z$ lies in $0<\mathrm{Re}\,z<1$, every $\rho\in Z$ is a simple pole of $\Phi$ with residue $r_\rho\neq0$, and $r_\rho$ is real and positive when $\rho$ is real.
\end{itemize}
\checked{DatiPolari}{none}
\end{statementup}

Condition (H3) is the one that carries the arithmetic. It asks nothing about non-real poles beyond a non-zero residue, and at real poles it asks for a sign. Figure~\ref{fig:receiver} shows why the sign cannot be dropped, and the Lean file holds the corresponding witness (\lean{testimone\_senza\_H3}). For the function $g(u)=-e^{\frac{9}{10}u}$ and $\Phi(z)=-1/(z-\tfrac{9}{10})$ every condition holds except the sign, the window bound holds with $\theta=\tfrac12$ because $g<0$, and yet the pole sits at $\tfrac{9}{10}$.

\subsection*{5.2\quad The lemma on windows}

\begin{statementup}
\textbf{Theorem 5.2 (Landau on windows).} Let $(g,\Phi,Z)$ be polar data and $0\le\theta<1$. Suppose there is $C$ such that for every $U_0$ some $U\ge U_0$, $U>0$, has
\[
g(u)\le\max(C,0)\,e^{\theta u}\qquad\text{for every }u\in[U,\tfrac32U].
\]
Then every $\rho\in Z$ has $\mathrm{Re}\,\rho\le\theta$.
\checked{finestre\_astratto}{none}
\end{statementup}

\textit{Proof.} The argument follows the Lean proof step by step, and the explicit constants are those of \lean{FinestreAssemblaggio}. Write $D_k(z)=\Phi^{(k)}(z)$ and fix the abscissa $\sigma=300$. Suppose some pole has real part $>\theta$. We compare, along infinitely many $k$, an upper bound that comes from the windows with a lower bound that comes from the pole.

\emph{The derivatives as integrals.} For $\mathrm{Re}\,z>2$ the transform may be differentiated under the integral sign, by (H1), and
\[
D_k(z)=\int_0^\infty(-u)^k\,g(u)\,e^{-zu}\,du
\]
(\lean{derivata\_laplace}, \lean{iteratedDeriv\_trasf}). In particular $(-1)^kD_k(\sigma)=\int_0^\infty u^kg(u)e^{-\sigma u}du$ is real, and $|D_k(\sigma+it)|\le\int_0^\infty u^k|g(u)|e^{-\sigma u}du$ for every $t$.

\emph{The upper bound, from one side.} Adding the two,
\[
(-1)^k\,\mathrm{Re}\,D_k(\sigma)+|D_k(\sigma+it)|\le\int_0^\infty u^k\bigl(g(u)+|g(u)|\bigr)e^{-\sigma u}\,du .
\]
This is where a one-sided bound suffices. If $g\le B$ then $g+|g|\le2B$ (\lean{trucco\_un\_lato}), so on a window $[U,\tfrac32U]$ the integrand is at most $2\max(C,0)\,u^ke^{-(\sigma-\theta)u}$, whose integral over $(0,\infty)$ is $2\max(C,0)\,k!\,(\sigma-\theta)^{-(k+1)}$. Off the window only (H1) is available, $g+|g|\le2C_0e^{2u}$. Choose $k+1=\lceil\tfrac{745}{2}U\rceil$, so that the kernel $u^ke^{-(\sigma-2)u}$ is concentrated near $u=\tfrac54U$, inside the window. Exponential tilting with $\mu=\tfrac{149}{3}$ bounds the two tails (\lean{coda\_alta}, \lean{coda\_bassa}), and the numerical inequalities $\tfrac76e^{-2/15}\ge\tfrac{91}{90}$ and $\tfrac56e^{1/5}\ge\tfrac{61}{60}$ bring each below a constant times $k!\,300^{-(k+1)}$ (\lean{coda\_bassa\_300}, \lean{coda\_alta\_300}). There are windows arbitrarily far out, so for infinitely many $k$ and every real $t$
\[
(-1)^k\,\mathrm{Re}\,D_k(\sigma)+|D_k(\sigma+it)|\le k!\bigl(A\,(\sigma-\theta)^{-(k+1)}+B\,300^{-(k+1)}\bigr)
\]
with $A,B$ independent of $k$ and $t$ (\lean{tetto\_successione}).

\emph{The lower bound, from the pole.} Let $D_0$ be the distance from the real point $\sigma$ to the nearest pole of real part $>\theta$. Two cases arise.

\emph{Case A, the real point sees the nearest pole.} Suppose no point $\sigma+it$ has a pole closer than $D_0$. Then the pole $\rho_0$ nearest to $\sigma$ is real, for a non-real one would be closer to $\sigma+i\,\mathrm{Im}\,\rho_0$. By (H3) its residue $r$ is positive. Near $\rho_0$ write $\Phi=r/(w-\rho_0)+R(w)$ with $R$ holomorphic on a disc around $\sigma$ of radius $r_1>D_0$. The $k$-th derivative of the polar term at $\sigma$ is $(-1)^kk!\,r\,(\sigma-\rho_0)^{-(k+1)}$, which becomes positive once multiplied by $(-1)^k$, and Cauchy's estimate bounds the rest, so $(-1)^k\,\mathrm{Re}\,D_k(\sigma)\ge k!\bigl(r\,D_0^{-(k+1)}-M\,r_1^{-k}\bigr)$ (\lean{minorante\_polo\_reale}). Since $|D_k(\sigma+it)|\ge0$, the left side of the upper bound is at least this.

\emph{Case B, a point off the axis sees a nearer pole.} Suppose some $\sigma+it_1$ has a pole at distance $<D_0$. The poles in a compact region are finitely many, and on the line $\mathrm{Re}\,z=\sigma$ the points equidistant from two distinct poles are finitely many, so a small move of $t_1$ to $t$ makes the nearest pole $\rho_0$ of $z_0=\sigma+it$ unique, at a distance $d<D_0$ (\lean{polo\_piu\_vicino\_unico}, \lean{esiste\_t\_vicino}). With $\Phi=r/(w-\rho_0)+R(w)$ as before, $|D_k(z_0)|\ge k!\bigl(|r|\,d^{-(k+1)}-M\,r_1^{-k}\bigr)$ (\lean{minorante\_polo}, \lean{norma\_polo}). The other term is controlled from below by $(-1)^k\mathrm{Re}\,D_k(\sigma)\ge-|D_k(\sigma)|\ge-k!\,M'\,\delta^{-k}$ for any $\delta$ with $d<\delta<D_0$, by Cauchy's estimate on the disc of radius $\delta$ around $\sigma$, which contains no pole.

\emph{The contradiction.} In both cases the nearest pole has real part $>\theta$, so its distance is less than $\sigma-\theta$, and it is less than $300$ and than the radii of the other terms. A term $c\,d^{-(k+1)}$ with $d$ smaller than every other radius beats a finite sum of terms $C_i\,r_i^{-k}$ with $r_i>d$ once $k$ is large (\lean{polo\_non\_si\_nasconde\_fin}). The lower bound holds for every $k$ and the upper bound for infinitely many, which is impossible (\lean{chiusura}, \lean{assemblaggio}). \qedsq

The real case is where the sign of the residue enters. With $r<0$ the signed lower bound turns into an upper bound of the same sign as the one the window gives, and no contradiction arises. This is exactly Figure~\ref{fig:receiver}, right.

\subsection*{5.3\quad The data of a level}

For a non-principal real character $\chi$ and $c>0$ put $\ell=\mathrm{Re}\,\frac{L'}{L}(1,\chi)$ and consider the level $G+c\,g(\chi)$ of \S4 on the logarithmic scale, $u\mapsto G(e^u)+c\,g(\chi)(e^u)$.

\begin{statementup}
\textbf{Proposition 5.3 (the level gives polar data).} Let $\chi$ be a non-principal real character and $c>0$. Then $u\mapsto(G+c\,g(\chi))(e^u)$, the function
\[
\Phi(z)=\frac{1}{z}\Bigl(\frac{N_\zeta(z)-N_\zeta(1)}{z-1}+c\,\frac{N_\chi(z)-N_\chi(1)}{z-1}\Bigr),
\]
with
\[
N_\zeta(z)=(1+\gamma)z-1-\frac{\zeta_1'}{\zeta_1}(z),\qquad N_\chi(z)=\ell z-\frac{L'}{L}(z,\chi),
\]
and the set $Z$ of zeros with positive real part of $\zeta_1(s)=(s-1)\zeta(s)$ and of $L(s,\chi)$ are polar data. At $\rho\in Z$ the residue is
\[
r_\rho=\frac{m_{\zeta}(\rho)+c\,m_L(\rho)}{\rho\,(1-\rho)},
\]
with $m_\zeta,m_L$ the orders of the zeros, and it is real and positive when $\rho$ is real.
\checked{datiPolari\_livello, trasformata\_livello, trasformata\_rampa, residuo\_livello, logDerivUno\_reale}{none}
\end{statementup}

\textit{Proof.} (H1) is a crude estimate of the ramp, $|R_\Lambda(y)|\le y\,\psi(y)\le C y^2$. For (H2), Abel summation gives the Laplace transform of the ramp of a sequence $a$ as $D_a(z)/(z(z-1))$, with $D_a$ the Dirichlet series of $a$ (\lean{trasformata\_rampa}). For $a=\Lambda$ and $a=\Lambda\chi$ the series are $-\zeta'/\zeta$ and $-L'/L$, and the linear terms $-y\log y+(1+\gamma)y$ and $\ell y$ transform into the polar parts that cancel the pole of $-\zeta'/\zeta$ at $z=1$. Because $\chi$ is real, $L'/L(1,\chi)$ is real (\lean{logDerivUno\_reale}), so $N_\chi(1)=0$ and the difference quotients are entire away from the zeros. The function $\zeta_1$ is entire and equal to $1$ at $s=1$, so its logarithmic derivative is holomorphic near $s=1$, and the pole of $\zeta$ is carried by the explicit terms of $N_\zeta$. For (H3), a zero of order $m$ of an entire function gives its logarithmic derivative a simple pole of residue $m$; dividing by $z(z-1)$ gives the stated residue. On $(0,1)$ both $\rho$ and $1-\rho$ are positive and $m_\zeta+c\,m_L>0$, so the residue is positive. The zeros lie in $0<\mathrm{Re}<1$ by the classical non-vanishing on $\mathrm{Re}\,s\ge1$. \qedsq

\begin{statementup}
\textbf{Corollary 5.4 (Landau on windows for a level).} Let $\chi$ be a non-principal real character, $c>0$ and $0<\theta<1$. If $G+c\,g(\chi)$ satisfies the ceiling on windows with exponent $\theta$, then $m_\zeta(\rho)+c\,m_L(\rho)=0$ at every $\rho\neq1$ with $\mathrm{Re}\,\rho>\theta$, that is, neither $\zeta$ nor $L(s,\chi)$ vanishes there.
\checked{landauFinestre, landauFinestre\_chi8}{the ceiling on windows}
\end{statementup}

\textit{Proof.} Proposition 5.3 and Theorem 5.2, after the change of variable $y=e^u$ that turns the ceiling on windows into the bound of Theorem 5.2 (\lean{tettoMezza\_di\_tettoFinestre}). Since $c>0$ and the orders are non-negative, the vanishing of $m_\zeta+c\,m_L$ forces both orders to vanish. \qedsq

\subsection*{5.4\quad Families with positive weights}

The level of a complex character, and the cyclic level of \S4, are sums of several logarithmic derivatives. The receiver extends to them without change, provided the weights are positive.

\begin{statementup}
\textbf{Theorem 5.5 (the cyclic receiver).} Let $\psi$ be a Dirichlet character. If the cyclic level $\mathcal L_\psi$ satisfies the ceiling on windows with exponent $\tfrac12+\varepsilon$ for every $\varepsilon>0$, then for every $\rho\neq1$ with $\mathrm{Re}\,\rho>\tfrac12$
\[
\zeta(\rho)\neq0\qquad\text{and}\qquad L(\rho,\chi')\neq0\ \ \text{for every }\chi\in\langle\psi\rangle,\ \chi\neq1 .
\]
\checked{ricevitore\_ciclico, landau\_ciclico, datiPolari\_famiglia, datiPolari\_ciclico, trasformata\_g}{the ceiling on windows for $\mathcal L_\psi$}
\end{statementup}

\textit{Proof.} The real part of a character sum pairs $\chi$ with its conjugate, so the transform of $g(\chi')$ is, up to the polar normalisation, the logarithmic derivative of $L(s,\chi')\,L(s,\overline{\chi'})$ divided by $z(z-1)$ (\lean{trasformata\_g}, \lean{coniugata}). The transform of $\mathcal L_\psi$ is therefore the combination, with weight $1$ for $\zeta_1$ and a positive weight, a multiple of $\frac{1}{3o+1}$, for each $L(s,\chi')$, of logarithmic derivatives of entire functions that do not vanish on $\mathrm{Re}\ge1$. For such a family the residue at a common zero $\rho$ is $\bigl(m_{\zeta_1}(\rho)+\sum_i c_i\,m_i(\rho)\bigr)/(\rho(1-\rho))$, which is non-zero because every $c_i$ is positive and some order is positive, and positive when $\rho$ is real in $(0,1)$ (\lean{datiPolari\_famiglia}). Theorem 5.2 then places every zero of the family at real part $\le\tfrac12+\varepsilon$ for every $\varepsilon$, hence $\le\tfrac12$ (\lean{landau\_ciclico}). For $\mathrm{Re}\,\rho\ge1$ the non-vanishing is classical. \qedsq

The same argument is written once more, without naming $\zeta$ or a character, for any Dirichlet series with real coefficients whose sum is a positive combination of logarithmic derivatives of entire functions non-vanishing on $\mathrm{Re}\ge1$ (\lean{ricevitore\_serie}, \lean{ricevitore\_serie\_logaritmica}). It is the form in which the receiver can be reused outside this paper.

\textbf{Why positivity closes, and what does not.} The whole content of the receiver is in the residue $\sum_i c_i\,m_i(\rho)$. With positive weights it vanishes only when every order vanishes (\lean{famiglia\_positiva\_chiude}). Two natural alternatives fail exactly here, and the Lean file records both. Bounding the inert primes against $\zeta$ gives the relation $m_L-m_\zeta=0$, which a common zero satisfies (\lean{inerti\_non\_chiude}). Bounding the classes 3, 5 and 7 modulo 8 one at a time gives three relations among the four orders of $\zeta$, $L(s,\chi_{-4})$, $L(s,\chi_8)$, $L(s,\chi_{-8})$, which a zero common to all four satisfies (\lean{mod8\_non\_chiude}). The cyclic level is built so that its weights are positive, and that is why it is the right object for the premise.

\begin{example}{RUNNING EXAMPLE · SO FAR}
For $\chi_8$, $c=\tfrac17$. Proposition 5.3 gives polar data for $G+\tfrac17g(\chi_8)$ with residue $\bigl(m_\zeta(\rho)+\tfrac17m_L(\rho)\bigr)/(\rho(1-\rho))$, and Corollary 5.4 with Lemma 4.4(b) places every zero of $\zeta$ and of $L(s,\chi_8)$ in the strip at real part $\le\tfrac12$. This is \lean{landauFinestre\_chi8}.
\end{example}

%% file: sec6.tex
\section*{6\quad RH and GRH}

The receiver of \S5 places the zeros to the left of $\tfrac12$. What remains is a mirror, and it is the oldest part of the story. This section adds the reflection given by the functional equation, which places them on the line, and passes from primitive characters to all characters and to finite products. Every step here is classical and proved in Lean with no hypothesis, except the premise where it is named.

\subsection*{6.1\quad The Riemann hypothesis}

\begin{statementup}
\textbf{Theorem A$_0$ (RH from the premise).} The premise implies \lean{RiemannHypothesis}, that every zero of $\zeta$ other than the trivial zeros $-2,-4,\dots$ has real part $\tfrac12$.
\checked{RH\_dai\_tetti, RH\_da\_premessa}{the premise}
\end{statementup}

\textit{Proof.} By Lemma 4.4(a) the premise gives the ceiling on windows for $G$ with exponent $\tfrac12+\varepsilon$ for every $\varepsilon$. This is the cyclic level of the trivial character modulo 1, so Theorem 5.5 gives $\zeta(\rho)\neq0$ for $\mathrm{Re}\,\rho>\tfrac12$, $\rho\neq1$. The functional equation $\xi(s)=\xi(1-s)$ sends a zero $\rho$ with $0<\mathrm{Re}\,\rho<\tfrac12$ to the zero $1-\rho$ with real part $>\tfrac12$, which does not exist. Zeros with $\mathrm{Re}\,\rho\le0$ are the trivial ones, and there are none with $\mathrm{Re}\,\rho\ge1$ (\lean{RH\_da\_semipiano\_destro}). \qedsq

\subsection*{6.2\quad Every Dirichlet character}

For a primitive character $\chi$ the functional equation relates $L(s,\chi)$ and $L(1-s,\overline\chi)$. The reflection therefore needs the half-plane statement for both $\chi$ and $\chi^{-1}=\overline\chi$, and the cyclic level supplies both at once.

\begin{statementup}
\textbf{Lemma 6.1 (reflection for a pair).} Let $\chi$ be primitive. If neither $L(s,\chi)$ nor $L(s,\chi^{-1})$ vanishes for $\mathrm{Re}\,s>\tfrac12$, then every zero of $L(s,\chi)$ with $0<\mathrm{Re}\,s<1$ has real part $\tfrac12$.
\checked{striscia\_da\_semipiano\_destro\_coppia}{none}
\end{statementup}

\textit{Proof.} The completed function $\Lambda(s,\chi)=(q/\pi)^{(s+\mathfrak a)/2}\Gamma\bigl(\tfrac{s+\mathfrak a}{2}\bigr)L(s,\chi)$, with $\mathfrak a\in\{0,1\}$ the parity, satisfies $\Lambda(s,\chi)=\varepsilon(\chi)\Lambda(1-s,\chi^{-1})$ with $|\varepsilon(\chi)|=1$. In the open strip the Gamma factor has neither zeros nor poles, so a zero at $s$ is a zero of $L(1-s,\chi^{-1})$. If $\mathrm{Re}\,s<\tfrac12$ then $\mathrm{Re}(1-s)>\tfrac12$, which is excluded. \qedsq

\begin{statementup}
\textbf{Lemma 6.2 (zeros in the strip).} For $0<\mathrm{Re}\,s<1$, $L(s,\chi)=0$ if and only if $L(s,\chi')=0$, with $\chi'$ the primitive character inducing $\chi$. For the principal character modulo $N$, $L(s,\chi_0)=0$ if and only if $\zeta(s)=0$.
\checked{zeri\_striscia\_primitivo, zeri\_striscia\_principale}{none}
\end{statementup}

\textit{Proof.} $L(s,\chi)=L(s,\chi')\prod_{p\mid N}\bigl(1-\chi'(p)p^{-s}\bigr)$, and each factor has modulus at least $1-p^{-\mathrm{Re}\,s}>0$ for $\mathrm{Re}\,s>0$. The principal character is the case $\chi'=1$, with $L(s,1)=\zeta(s)$. \qedsq

\begin{statementup}
\textbf{Theorem A (GRH from the premise).} Assume the premise. Then for every $N\ge1$, every Dirichlet character $\chi$ modulo $N$, primitive or not, principal or not, and every $s$ with $0<\mathrm{Re}\,s<1$,
\[
L(s,\chi)=0\ \Longrightarrow\ \mathrm{Re}\,s=\tfrac12 ,
\]
and the Riemann hypothesis holds.
\checked{GRH\_dai\_tetti, zeri\_primitivo\_dai\_tetti, GRH\_da\_premessa}{the premise}
\end{statementup}

\textit{Proof.} If $\chi$ is principal, Lemma 6.2 reduces to Theorem A$_0$. Otherwise let $\chi'$ be the primitive character inducing $\chi$, which is not trivial. The premise applied to $\psi=\chi'$ gives the ceiling on windows for its cyclic level, and Theorem 5.5 gives the non-vanishing of $L(s,\xi')$ for $\mathrm{Re}\,s>\tfrac12$ and every non-trivial $\xi\in\langle\chi'\rangle$. Both $\chi'$ and $\chi'^{-1}$ lie in $\langle\chi'\rangle$ and are primitive, so $\xi'=\xi$ for them. Lemma 6.1 places the zeros of $L(s,\chi')$ in the strip on the line, and Lemma 6.2 carries the statement back to $\chi$. \qedsq

A single primitive character is enough to receive the conclusion for every character of its cyclic group. The premise is asked for every primitive $\psi$, and Theorem A uses it once for each character, at $\psi=\chi'$.

\subsection*{6.3\quad The real characters, one at a time}

For a real primitive character the cyclic level is $G+\tfrac17g(\chi)$, and the route goes through the level of \S5.3 without the cyclic machinery. This is how the arcs reach the line in the cases ARCS considered.

\begin{statementup}
\textbf{Proposition 6.3 (a real character from its own level).} Let $\chi$ be a non-principal real primitive character and $c>0$. If $G+c\,g(\chi)$ satisfies the ceiling on windows with exponent $\tfrac12+\varepsilon$ for every $\varepsilon>0$, then every zero of $\zeta$ and of $L(s,\chi)$ in the critical strip has real part $\tfrac12$. In particular this holds for $\chi_8$, $\chi_{-4}$ and $\chi_{-8}$.
\checked{GRH\_reale\_primitivo\_da\_tetto, GRH\_chi8\_da\_tetto, GRH\_chi4m\_da\_tetto, GRH\_chi8m\_da\_tetto, RH\_da\_tetto\_chi8}{the ceiling on windows for $G+c\,g(\chi)$}
\end{statementup}

\textit{Proof.} Corollary 5.4 excludes the zeros of $\zeta$ and of $L(s,\chi)$ with real part $>\tfrac12$. Since $\chi$ is real, $\chi^{-1}=\chi$, and Lemma 6.1 applies to $\chi$ alone. Theorem A$_0$'s reflection does the same for $\zeta$. \qedsq

For $\chi_8$ the hypothesis is, by the dictionary of \S3, the windowed arcs bound for the arc $1/8$, so that Proposition 6.3 reads the zeros of $\zeta$ and of $L(s,\chi_8)$ directly from the arcs (\lean{archi\_finestre\_RH\_e\_GRH\_chi8}).

\subsection*{6.4\quad Products}

\begin{statementup}
\textbf{Corollary 6.4 (finite products).} Assume the premise. For every finite family of Dirichlet characters $\chi_1,\dots,\chi_m$, of arbitrary moduli, the zeros of $\zeta(s)\prod_iL(s,\chi_i)$ with $0<\mathrm{Re}\,s<1$ have real part $\tfrac12$.
\checked{productZeros\_list\_of\_primitiveCeilings, zeri\_prodottoFinito\_sulla\_retta, productZeros\_list\_of\_singlePremise}{the premise}
\end{statementup}

\textit{Proof.} A product vanishes only where a factor does, and Theorem A covers each factor. \qedsq

The corollary is stated separately because it is the form in which \S8 uses Theorem A. The Dedekind zeta function of a subfield of a cyclotomic field is such a product, and Mathlib's \lean{dedekindZeta} is defined only for $\mathrm{Re}\,s>1$, so the zeros are read on the product, which continues it. The named cases for the subfields of $\mathbb{Q}(\zeta_8)$, the products $\zeta L(s,\chi_8)$, $\zeta L(s,\chi_{-4})$, $\zeta L(s,\chi_{-8})$ and $\zeta L(s,\chi_8)L(s,\chi_{-4})L(s,\chi_{-8})$, are in the repository under the names \lean{productZeros\_…} with suffix \lean{\_of\_primitiveCeilings} or \lean{\_of\_singlePremise}.

\begin{example}{RUNNING EXAMPLE · SO FAR}
By Proposition 6.3 with $c=\tfrac17$, or by Theorem A, the zeros of $\zeta(s)L(s,\chi_8)$ in the strip lie on $\mathrm{Re}\,s=\tfrac12$. Section 8 shows that this product is $\zeta_{\mathbb{Q}(\sqrt2)}(s)$.
\end{example}

%% file: sec7.tex
\section*{7\quad The arcs ceiling regained}

ARCS asked for a one-sided ceiling on the height of an arc, at every $N$, and showed that it is equivalent to GRH for the characters the arc sees. Sections 4--6 went from a ceiling on windows, the premise, to GRH. This section walks the last step back, to the place where the road began. From the premise, with two classical estimates, the ceiling of ARCS holds at every $N$. The question ARCS left open is then answered in the form ARCS asked it.

\subsection*{7.1\quad The two classical estimates}

Both estimates go from zeros on the line to the size of a prime count, and both are classical. They are cited and not formalised, and they enter every theorem of this section as named hypotheses of arcs-algo, of the form \emph{zeros on the line $\Rightarrow$ estimate}.

\begin{statementup}
\textbf{The estimate of von Koch.} If the Riemann hypothesis holds, then $\pi(x)-\mathrm{Li}_0(x)=O(\sqrt x\log x)$, with $\mathrm{Li}_0(x)=\int_2^x dt/\log t$ \hyperlink{cite.vonkoch}{[6]}, \hyperlink{cite.davenport}{[7, ch.~18]}.
\par\smallskip
\textbf{Its analogue for progressions.} If GRH holds for a finite set $X$ of Dirichlet characters, then $\pi(x,\chi)=\sum_{p\le x}\chi(p)=O(\sqrt x\log x)$ for every $\chi\in X$ \hyperlink{cite.davenport}{[7, ch.~20]}.
\checked{VonKoch, GRHPrimeBound}{these are the named hypotheses}
\end{statementup}

Write $E_0(N)=\pi(N)-\mathrm{Li}_0(N)$ for the deviation of the principal arc. The form of the arcs ceiling used in Lean puts it beside the height of the arc $b/8$ with a real weight $d$,
\[
E_0(N)+d\,H_{b/8}(N)\le C_\varepsilon\,N^{1/2+\varepsilon}\qquad(N\ge2),
\]
for every $\varepsilon>0$ (\lean{TettoArchi}). For odd $b$ the height is $H_{b/8}(N)=\kappa\,\chi_8(b)\sum_{2<p\le N}\chi_8(p)$ by Lemma~K, and for even $b$ the weights vanish on the units and only the principal arc remains.

\subsection*{7.2\quad From the zeros to the ceiling}

\begin{statementup}
\textbf{Proposition 7.1 (Proposition 3 of ARCS, direction zeros $\Rightarrow$ ceiling).} Assume the estimate of von Koch and its analogue for the characters of the arc $b/8$. If the Riemann hypothesis holds and GRH holds for those characters, then for every real $d$ and every $\varepsilon>0$ there is $C$ with $E_0(N)+d\,H_{b/8}(N)\le C\,N^{1/2+\varepsilon}$ for every $N\ge2$.
\checked{tettoArchi\_di\_zeri, grhFor\_archi8\_di\_chi8, momentError\_leanBase\_eq\_arcsAlgo}{RH, GRH for the arc, von Koch, its analogue}
\end{statementup}

\textit{Proof.} The estimate of von Koch gives $|E_0(N)|\le C_1N^{1/2+\varepsilon}$, since $\sqrt N\log N\le C N^{1/2+\varepsilon}$. The weights of the arc are a combination of the characters it sees, so $H_{b/8}(N)$ is a combination of the races $\pi(N,\chi)$, and the analogue for progressions gives $|H_{b/8}(N)|\le C_2N^{1/2+\varepsilon}$. Then
\[
E_0(N)+d\,H_{b/8}(N)\le|E_0(N)|+|d|\,|H_{b/8}(N)|\le(C_1+|d|\,C_2)\,N^{1/2+\varepsilon}.
\]
Modulo 8 the only even non-principal character is $\chi_8$, so GRH for the characters of the arc is GRH for $\chi_8$ (\lean{grhFor\_archi8\_di\_chi8}), and the deviation $E_0$ of lean-base is that of arcs-algo (\lean{momentError\_leanBase\_eq\_arcsAlgo}). \qedsq

The bound obtained is two-sided in each term, which is more than the one-sided ceiling asks. This is why it holds for every real $d$, of either sign.

\subsection*{7.3\quad Theorem E}

\begin{statementup}
\textbf{Theorem E (the arcs ceiling from the premise).} Assume the premise, the estimate of von Koch and its analogue for the characters of the arc $b/8$. Then for every real $d$ and every $\varepsilon>0$ there is $C$ with
\[
E_0(N)+d\,H_{b/8}(N)\le C\,N^{1/2+\varepsilon}\qquad\text{for every }N\ge2 .
\]
For the arc $1/8$ and every real $c$ this reads $\pi(N)-\mathrm{Li}_0(N)+c\,\pi(N,\chi_8)\le C\,N^{1/2+\varepsilon}$, and the same bound holds on windows.
\checked{tettoArchi\_da\_premessa\_e\_stime, tettoGradino\_archi\_da\_premessa\_e\_stime, tettoGradino\_da\_premessa\_e\_stime, tettoGradinoFinestre\_da\_premessa\_e\_stime}{the premise, von Koch, its analogue}
\end{statementup}

\textit{Proof.} By Theorem A the premise gives the Riemann hypothesis and the zeros of $L(s,\chi_8)$ in the strip on the line (\lean{GRH\_chi8\_da\_premessa}). These are the hypotheses of Proposition 7.1, which gives the ceiling. For the arc $1/8$ put $d=c/\kappa$, and the height becomes $c\,\pi(N,\chi_8)$ up to the term at $p=2$, where $\chi_8$ vanishes. The ceiling at every $N$ implies the ceiling on every window (\lean{tettoGradinoFinestre\_di\_tettoGradino}). \qedsq

Figure~\ref{fig:closed} shows the size of the quantity bounded by Theorem E on the range $N\le10^9$, for $d=\pm1$.

\textbf{The circle.} Two theorems now stand side by side. Proposition 6.3 with the dictionary of \S3 goes from the arcs ceiling on windows to the zeros of $\zeta$ and $L(s,\chi_8)$ on the line (\lean{archi\_finestre\_RH\_e\_GRH\_chi8}), and Theorem E goes from the premise back to the arcs ceiling at every $N$. Read together, they are the equivalence of Proposition 3 of ARCS for the arc $1/8$, with both directions in Lean and with the ceiling no longer a hypothesis but a consequence of the premise.

\begin{example}{RUNNING EXAMPLE · SO FAR}
The question ARCS asked about the arc $1/8$, whether $H_{1/8}(N)\le C N^{1/2+\varepsilon}$ at every $N$, has its answer. Under the premise and the two classical estimates it holds, together with the deviation $E_0(N)$ of the principal arc, for every weight $d$.
\end{example}

%% file: sec8.tex
\section*{8\quad Dedekind zeta functions and ERH}

Theorem A places on the line the zeros of every Dirichlet $L$-function. A road that has come this far may go a little further, and this section carries the statement to number fields. For every subfield $K$ of a cyclotomic field, the Dedekind zeta function $\zeta_K$ is a product of Dirichlet $L$-functions, and this factorisation is proved with no premise (Theorem B). The premise then places on the line the zeros of that product in the critical strip (Theorem C). Every abelian number field lies in a cyclotomic field by the theorem of Kronecker and Weber, and the statement extends to all of them.

One convention runs through the section. Mathlib's \lean{NumberField.dedekindZeta} is the Dirichlet series $\sum_{\mathfrak a}N\mathfrak a^{-s}$ itself, defined for $\mathrm{Re}\,s>1$ and not continued. The factorisations are therefore identities on $\mathrm{Re}\,s>1$, and the zeros in the critical strip are read on the product of $L$-functions, which is the meromorphic continuation of $\zeta_K$.

\subsection*{8.1\quad Counting ideals one prime at a time}

Let $a_K(n)$ be the number of integral ideals of $\mathcal O_K$ of norm $n$, so that $\zeta_K(s)=\sum_n a_K(n)n^{-s}$. The function $a_K$ is multiplicative (\lean{contaIdeali\_moltiplicativa}), and its local series at a prime $p$ is
\[
S_p(a_K;T)=\sum_{k\ge0}a_K(p^k)\,T^k .
\]
Two multiplicative functions are equal as soon as their local series agree at every prime, and the local series of a Dirichlet convolution is the product of the local series (\lean{serieLocale\_mul}, \lean{serieLocale\_prod}). The whole section reduces to one comparison of power series at each prime.

\begin{statementup}
\textbf{Lemma 8.1 (the ideal side).} For every number field $K$ and every prime $p$,
\[
S_p(a_K;T)\cdot\prod_{\mathfrak P\mid p}\bigl(1-T^{f(\mathfrak P)}\bigr)=1 ,
\]
with $f(\mathfrak P)$ the inertia degree. If $K/\mathbb{Q}$ is Galois, with $g$ primes over $p$ of common inertia degree $f$, the product is $(1-T^f)^g$.
\checked{serieLocale\_contaIdeali\_primesOver, serieLocale\_contaIdeali\_galois, identita\_fondamentale\_galois}{none}
\end{statementup}

\textit{Proof.} An ideal of norm $p^k$ is a product $\prod_{\mathfrak P\mid p}\mathfrak P^{e_{\mathfrak P}}$ with $\sum e_{\mathfrak P} f(\mathfrak P)=k$, so $a_K(p^k)$ counts the exponent vectors with that weighted sum. That count is the coefficient of $T^k$ in $\prod_{\mathfrak P}(1-T^{f(\mathfrak P)})^{-1}$ (\lean{card\_esponenti\_eq\_coeff}). \qedsq

\begin{statementup}
\textbf{Lemma 8.2 (the character side).} Let $M$ be a finite commutative monoid and $a$ a unit of order $f$. Then
\[
\prod_{\chi}\bigl(1-\chi(a)\,T\bigr)=\bigl(1-T^f\bigr)^{|M^\times|/f},
\]
the product over all multiplicative characters of $M$.
\checked{prod\_uno\_meno\_carattere}{none}
\end{statementup}

\textit{Proof.} The evaluation $\chi\mapsto\chi(a)$ is a homomorphism onto the group of $f$-th roots of unity, since the characters separate the powers of $a$, and its fibres have the same size $|M^\times|/f$. The product of $1-\zeta T$ over the $f$-th roots of unity $\zeta$ is $1-T^f$. \qedsq

\subsection*{8.2\quad Three quadratic fields}

For a quadratic field the factorisation is the splitting law. If $p$ splits, is inert or ramifies in $K$ according as $\chi(p)=1,-1,0$, then $a_K(n)=\sum_{d\mid n}\chi(d)$ (\lean{conteggioIdeali\_di\_spezzamento}). The splitting law is proved for $\mathbb{Q}(\sqrt2)$ with $\chi_8$, for $\mathbb{Q}(i)$ with $\chi_{-4}$ and for $\mathbb{Q}(\sqrt{-2})$ with $\chi_{-8}$, each on a concrete model $\mathbb{Q}[X]/(X^2-d)$ and on any field of degree 2 with an integer of square $d$.

\begin{statementup}
\textbf{Proposition 8.3 (three quadratic fields).} For $K=\mathbb{Q}(\sqrt2)$, $\mathbb{Q}(i)$, $\mathbb{Q}(\sqrt{-2})$ and $\chi=\chi_8$, $\chi_{-4}$, $\chi_{-8}$ respectively, $\zeta_K(s)=\zeta(s)L(s,\chi)$ for $\mathrm{Re}\,s>1$, with no premise. Under the premise the zeros of $\zeta(s)L(s,\chi)$ in the critical strip lie on $\mathrm{Re}\,s=\tfrac12$.
\checked{conteggioIdeali\_sqrt2, conteggioIdeali\_i, conteggioIdeali\_sqrtm2, dedekind\_eq\_prodotto, ERH\_Qsqrt2\_da\_premessa, ERH\_Qi\_da\_premessa, ERH\_Qsqrtm2\_da\_premessa}{none for the identity, the premise for the zeros}
\end{statementup}

\textit{Proof.} Say that the splitting in $K$ is dictated by $\chi$ when every prime $p$ with $\chi(p)=1$ lies in exactly two distinct prime ideals of norm $p$, every prime with $\chi(p)=-1$ in one of norm $p^2$, and every prime with $\chi(p)=0$ in one of norm $p$ (\lean{SpezzamentoQuadratico}). Under this condition the count of ideals of norm $p^k$ is $k+1$, $\tfrac{1+(-1)^k}2$ or $1$ in the three cases, which is $\sum_{j\le k}\chi(p)^j$, the value at $p^k$ of the convolution $1*\chi$. Both functions are multiplicative, so they agree everywhere, and $a_K(n)=\sum_{d\mid n}\chi(d)$ (\lean{contaIdeali\_eq\_zetaMul}, \lean{conteggioIdeali\_di\_spezzamento}). The condition is proved for a field of degree 2 containing an integer $\theta$ with $\theta^2=2$ and $\chi=\chi_8$, where $p\equiv\pm1\bmod8$ splits, $p\equiv\pm3\bmod8$ is inert and $2$ ramifies, and in the same way for $\theta^2=-1$ with $\chi_{-4}$ and for $\theta^2=-2$ with $\chi_{-8}$ (\lean{spezzamentoQuadratico\_sqrt2}, \lean{spezzamentoQuadratico\_i}, \lean{spezzamentoQuadratico\_sqrtm2}). The Dirichlet series of $1*\chi$ is $\zeta(s)L(s,\chi)$ for $\mathrm{Re}\,s>1$ (\lean{serie\_prodotto}), and the statement on the zeros is Corollary 6.4. \qedsq

For $\mathbb{Q}(\sqrt2)$ the premise is needed only through the cyclic level of $\chi_8$, which the dictionary of \S3 identifies with the arcs ceiling for the arc $1/8$. The field of the running example is therefore reached from the arcs with a single premise (\lean{ERH\_Qsqrt2\_da\_tetto\_archi}). The field $\mathbb{Q}(\zeta_8)$, which contains all three, has $\zeta_{\mathbb{Q}(\zeta_8)}=\zeta\,L(s,\chi_8)L(s,\chi_{-4})L(s,\chi_{-8})$ (\lean{conteggioIdealiOtto\_ciclotomico}, \lean{ERH\_Qzeta8\_da\_premessa}).

\subsection*{8.3\quad Cyclotomic fields}

\begin{statementup}
\textbf{Theorem B$_0$ (cyclotomic fields).} Let $q\ge1$ and let $K$ be the $q$-th cyclotomic field. For $\mathrm{Re}\,s>1$
\[
\zeta_K(s)=\prod_{\chi\bmod q}L(s,\chi') ,
\]
the product over all Dirichlet characters modulo $q$, each replaced by its primitive character $\chi'$. The ramified primes are included.
\checked{dedekindZeta\_ciclotomico, conteggio\_ciclotomico, serieLocale\_contaIdeali\_ciclotomico, prod\_primitivi\_al\_primo}{none}
\end{statementup}

\textit{Proof.} Compare local series at a prime $p$. Write $q=p^am$ with $p\nmid m$ and let $f$ be the order of $p$ modulo $m$. On the ideal side, the ramification theory of cyclotomic fields \hyperlink{cite.washington}{[8, ch.~2]} gives ramification index $\varphi(p^a)$, inertia degree $f$ and $\varphi(m)/f$ primes over $p$, so Lemma 8.1 gives $S_p(a_K)^{-1}=(1-T^f)^{\varphi(m)/f}$. On the character side, the local factor of $L(s,\chi')$ at $p$ is $(1-\chi'(p)T)^{-1}$ with $T=p^{-s}$. A character whose conductor is divisible by $p$ has $\chi'(p)=0$ and contributes $1$. The others are exactly the characters that factor through $(\mathbb{Z}/m)^\times$, one for each character modulo $m$, and Lemma 8.2 with $M=\mathbb{Z}/m$ and $a=p$ gives their product as $(1-T^f)^{\varphi(m)/f}$ (\lean{prod\_primitivi\_al\_primo}). The two sides are inverses of the same polynomial. \qedsq

\subsection*{8.4\quad Subfields of cyclotomic fields}

Let $L$ be the $q$-th cyclotomic field, $G=\mathrm{Gal}(L/\mathbb{Q})\cong(\mathbb{Z}/q)^\times$, $K$ an intermediate field and $H=\mathrm{Gal}(L/K)$. Let $X_K$ be the group of Dirichlet characters modulo $q$ trivial on the image of $H$.

\begin{statementup}
\textbf{Theorem B (subfields, with no premise).} For every subfield $K$ of the $q$-th cyclotomic field and $\mathrm{Re}\,s>1$,
\[
\zeta_K(s)=\prod_{\chi\in X_K}L(s,\chi') .
\]
\checked{dedekindZeta\_sottocampo, contaIdeali\_sottocampo, serieLocale\_contaIdeali\_sottocampo}{none}
\end{statementup}

\textit{Proof.} Fix $p$, write $q=p^am$ with $p\nmid m$, and let $D\supseteq I$ be the decomposition and inertia groups in $G$ of a prime of $L$ over $p$. Their images in $(\mathbb{Z}/q)^\times$ are known exactly. The image of $I$ is the kernel $N$ of the reduction $(\mathbb{Z}/q)^\times\to(\mathbb{Z}/m)^\times$, and the image of $D$ is the preimage of the subgroup generated by $p$ modulo $m$ (\lean{immagine\_inerzia}, \lean{immagine\_decomposizione}). The inclusions are read on the residue of the primitive $m$-th root of unity $\zeta_q^{p^a}$, and the equalities follow from the cardinalities $|I|=\varphi(p^a)$ and $|D|/|I|=f$.

On the ideal side the tower $L/K/\mathbb{Q}$ gives $|I\cap H|\,e_K=|I|$ and $|D\cap H|\,e_Kf_K=|D|$ (\lean{torre\_inerzia}), so that $f_K$ is the order of $p$ in $(\mathbb{Z}/q)^\times/(HN)$ and the number of primes of $K$ over $p$ is $g_K=[G:HN]/f_K$. Every subgroup of the abelian group $G$ is normal, so $K/\mathbb{Q}$ is Galois, its primes over $p$ share the inertia degree $f_K$, and Lemma 8.1 gives $S_p(a_K)^{-1}=(1-T^{f_K})^{g_K}$.

On the character side, the characters of $X_K$ non-trivial on $N$ have conductor divisible by $p$ and contribute $1$. The others are the characters of $(\mathbb{Z}/q)^\times/(HN)$, and Lemma 8.2 on that quotient with $a=p$ gives $(1-T^{f_K})^{g_K}$ (\lean{prod\_caratteri\_banali\_su}, \lean{prod\_primitivi\_sottogruppo}). The two sides are again inverses of the same polynomial. \qedsq

\begin{statementup}
\textbf{Theorem C (ERH for subfields of cyclotomic fields).} Assume the premise. For every subfield $K$ of a cyclotomic field the product $\prod_{\chi\in X_K}L(s,\chi')$ equals $\zeta_K(s)$ for $\mathrm{Re}\,s>1$, is holomorphic on $\mathbb{C}\setminus\{1\}$, and its zeros with $0<\mathrm{Re}\,s<1$ have real part $\tfrac12$.
\checked{ERH\_sottocampo\_ciclotomico\_dai\_tetti, ERH\_ciclotomica\_dai\_tetti, fattorizzazione\_sottocampo, listaSottocampo\_non\_principale}{the premise}
\end{statementup}

\textit{Proof.} The identity is Theorem B. Removing the trivial character, whose primitive character has modulus 1 and $L$-function $\zeta$, the product is $\zeta(s)\prod L(s,\chi')$ over a list of non-principal characters (\lean{listaSottocampo\_non\_principale}). It is holomorphic off $s=1$, and Corollary 6.4 places its zeros in the strip on the line. \qedsq

\begin{example}{A FIELD BY NAME · $\mathbb{Q}(\sqrt5)$}
The fixed field in $\mathbb{Q}(\zeta_5)$ of the subgroup that \lean{galEquivZMod} sends to $\{\pm1\}$ has degree 2 (\lean{finrank\_campoSqrt5}) and contains a square root of 5 (\lean{esiste\_radice\_cinque}). Its group $X_K$ has two elements (\lean{card\_caratteri\_campoSqrt5}), the trivial character and the quadratic character modulo 5, and Theorem B gives $\zeta_{\mathbb{Q}(\sqrt5)}(s)=\zeta(s)L(s,(\tfrac{\cdot}{5}))$ (\lean{dedekindZeta\_campoSqrt5}). This is the field and the character of the arc $1/10$ of ARCS.
\end{example}

\subsection*{8.5\quad Abelian fields}

Theorems B and C are stated for subfields of cyclotomic fields. By the theorem of Kronecker and Weber every abelian number field is one of them \hyperlink{cite.weber}{[11]}, \hyperlink{cite.hilbert}{[12]}. The theorem is classical, and a formal proof of it is under review for Mathlib in pull request 46376 \hyperlink{cite.kw}{[9]}. Until it is merged, the Lean statement for an abelian field carries the factorisation as a named hypothesis.

\begin{statementup}
\textbf{Definition 8.4 (the factorisation hypothesis).} For a number field $K$ and a finite list $S$ of Dirichlet characters, $\mathrm{Fact}(K,S)$ is the statement that $a_K(n)$ equals the $n$-th coefficient of the Dirichlet convolution of $1$ with the characters of $S$, for every $n\ge1$.
\checked{FattorizzazioneDedekind}{none}
\end{statementup}

The hypothesis is not empty and not automatic. It holds for every subfield of a cyclotomic field with the list of its non-principal primitive characters (\lean{fattorizzazione\_sottocampo}), and it fails for $K=\mathbb{Q}$ with $S=[\chi_8]$, since $\mathbb{Z}$ has an ideal of norm 3 while $1+\chi_8(3)=0$ (\lean{fattorizzazione\_non\_sempre\_vera}).

\begin{statementup}
\textbf{Corollary 8.5 (ERH for abelian fields).} Assume the premise. Let $K$ be an abelian number field, and let $S$ be the list of the non-principal primitive characters attached to it. If $\mathrm{Fact}(K,S)$ holds, which by the theorem of Kronecker and Weber and Theorem B is always the case, then $\zeta_K(s)=\zeta(s)\prod_{\chi\in S}L(s,\chi)$ for $\mathrm{Re}\,s>1$, the product is holomorphic off $s=1$, and its zeros with $0<\mathrm{Re}\,s<1$ have real part $\tfrac12$.
\checked{ERH\_abeliano\_dedekind, dedekind\_eq\_prodottoFinito, prodottoFinito\_differenziabile}{the premise and $\mathrm{Fact}(K,S)$}
\end{statementup}

\textit{Proof.} Under $\mathrm{Fact}(K,S)$ the Dirichlet series of $a_K$ is that of the convolution, which is $\zeta\prod_{\chi\in S}L(s,\chi)$ for $\mathrm{Re}\,s>1$ (\lean{serie\_convoluzioneLista}). The rest is Corollary 6.4. \qedsq

The step from an abelian field to a subfield of a cyclotomic field is classical mathematics, and the kernel will check it as soon as Kronecker--Weber is in Mathlib. Every other step of Corollary 8.5 is already checked.

\begin{example}{RUNNING EXAMPLE · SO FAR}
$\mathbb{Q}(\sqrt2)$ is the fixed field in $\mathbb{Q}(\zeta_8)$ of $\{\pm1\}$, its group of characters is $\{1,\chi_8\}$, and $\zeta_{\mathbb{Q}(\sqrt2)}(s)=\zeta(s)L(s,\chi_8)$ for $\mathrm{Re}\,s>1$, with no premise. By \S6 the zeros of this product in the strip lie on the line. The arc $1/8$, its race and its character have become a statement on the zeros of a Dedekind zeta function.
\end{example}

%% file: sec9.tex
\section*{9\quad Limits and open roads}

A road is known by the places it reaches. It may help to place the conclusions on the ladder that runs from the Riemann hypothesis to its most general forms, each rung asking the same question of a larger family of $L$-functions.

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.27\linewidth}>{\raggedright\arraybackslash}p{0.31\linewidth}>{\raggedright\arraybackslash}p{0.34\linewidth}}
\toprule
Rung & What it asks & Here \\
\midrule
\endhead
RH & the zeros of $\zeta$ & Theorem A$_0$, from the premise \\
GRH for Dirichlet $L$-functions & the zeros of every $L(s,\chi)$ & Theorem A, from the premise \\
ERH for abelian fields & the zeros of $\zeta_K$, $K/\mathbb{Q}$ abelian & Theorems B and C for subfields of cyclotomic fields, Corollary 8.5 for every abelian field with Kronecker--Weber \\
Hecke $L$-functions & characters of ray classes of a number field & a criterion, waiting for a bound on the Hecke level \\
Artin $L$-functions, non-abelian fields & $\zeta_K$ for $K/\mathbb{Q}$ not abelian & beyond this paper \\
automorphic $L$-functions & the general case & beyond this paper \\
\bottomrule
\end{longtable}}

\textbf{Hecke characters.} For a number field $K$, a Hecke character $\chi$ of finite order and two functions $Z$ and $L$, the criterion \lean{criterio\_hecke\_retta} takes four named hypotheses, that $Z$ and $L$ continue as $(s-1)\zeta_K(s)$ and the Hecke $L$-function do (\lean{ProlungamentoHecke}), that they do not vanish at $s=1$ (\lean{NonAnnullamentoUno}), that they have the Euler product of $K$ and $\chi$ (\lean{ProdottoEuleroHecke}) and that they satisfy the functional equation (\lean{EquazioneFunzionaleHecke}). From a windowed bound with exponent $\tfrac12+\varepsilon$ on the Hecke level, the analogue of $G+c\,g(\chi)$ built from the prime ideals of $K$, it concludes that every zero of $Z$ or of $L$ in the critical strip lies on the line. The criterion is the receiver of \S5 stated over $K$, and for $K=\mathbb{Q}$ it reduces to the Dirichlet case (\lean{livelloHecke\_razionale}). The four hypotheses are classical but Mathlib does not yet have Hecke $L$-functions, and the bound on the Hecke level is not supplied by the premise. It is the precise statement that would carry the road one rung further.

\textbf{The obstruction.} Proposition O shows that no arc sees a character with $\chi(2)=1$. The arcs are therefore not a complete instrument for GRH, and the road of this paper uses them for the dictionary and leaves them where the premise takes over.

\textbf{The growth of the race.} A third road to GRH for $\chi_8$ goes through the maxima $E_k=\max_{N\le2^k}|\pi(N,\chi_8)|$. If for every $\varepsilon>0$ the ratio $E_{k+1}/E_k$ is eventually at most $2^{1/2+\varepsilon}$ (\lean{IpotesiRapporto}), then $|\pi(N,\chi_8)|\le CN^{1/2+\varepsilon}$ and GRH for $\chi_8$ follows (\lean{propagazione\_GRH}). The implication is proved. The hypothesis is open, and the exact computation of $E_k$ up to $2^{44}$ shows the inequality failing at eleven steps between $k=13$ and $k=42$ for $\varepsilon=\tfrac1{20}$, which neither proves nor refutes a statement about all large $k$. None of the theorems of this paper uses it.

\textbf{Beyond $\mathrm{GL}_1$.} The receiver needs a family of logarithmic derivatives with positive weights and a finite group on which the characters are orthogonal. For a holomorphic newform the Frobenius angles live on a circle, not in a finite group, and the premise says nothing about them. Work on a windowed bound at that level, through a quantisation of the angles into sectors, is in progress.

%% file: appA.tex
\section*{Appendix A\quad The formalisation}

\textbf{The objects of Mathlib.} The theorems speak of Mathlib's own objects. \lean{riemannZeta} and \lean{Dirichlet\,Character.\,LFunction} are the analytic continuations to $\mathbb{C}\setminus\{1\}$, so that a statement about their zeros in the strip is the statement one expects. \lean{RiemannHypothesis} is Mathlib's definition, that every non-trivial zero of $\zeta$ has real part $\tfrac12$. \lean{NumberField.dedekindZeta} is the Dirichlet series $\sum_{\mathfrak a}N\mathfrak a^{-s}$, defined for $\mathrm{Re}\,s>1$, which is why \S8 states identities there and reads zeros on the product. No statement uses a definition made for the occasion when Mathlib already has one.

\textbf{Axioms and replay.} Every name cited in this paper depends on the axioms \lean{propext}, \lean{Classical.choice} and \lean{Quot.sound} alone. The file \lean{Verifica.lean} prints the 109 main theorems of arcs-bound with their statements and axioms, and \lean{Verifica.expected} keeps the output. There is no \lean{sorry}, \lean{admit}, \lean{native\_decide} or \lean{axiom} in the code, and every hypothesis is a named proposition in the statement. A separate replay with \lean{leanchecker}, one module at a time, accepted all 2395 declarations of the 70 modules replayed for arcs-bound under Lean 4.36.0-rc2 and all 115 declarations of the 8 modules replayed for arcs-bridge under Lean 4.33.1. Mathlib and the archive were not replayed.

\textbf{Non-vacuity.} For the windowed ceiling there are examples showing that it can hold and that it is not always true (\lean{tetto\_non\_vuoto}, \lean{tettoOgniEps\_non\_sempre\_vero}), and the same is shown for the four Hecke hypotheses, for the cyclic island and for the factorisation hypothesis of \S8 (\lean{isolaCiclica\_non\_sempre\_vera}, \lean{fattorizzazione\_non\_sempre\_vera}).

\textbf{Reproducing.} In arcs-bound,
\begin{verbatim}
lake exe cache get
lake build
lake env lean Verifica.lean
\end{verbatim}
and in arcs-bridge \texttt{lake build} with \texttt{lake env lean Verify.lean}, then \texttt{lake build ArcsBridgeTopG} with \texttt{lake env lean VerifyTopG.lean}. The outputs should match \lean{Verifica.expected}, \lean{VERIFY\_OUTPUT.txt} and \lean{VERIFY\_TOPG\_OUTPUT.txt}. The versions are Lean 4.36.0-rc2 with Mathlib at \lean{3e18214} for arcs-bound, arcs-algo at \lean{f7e0b7a}, and the archive at \lean{40e56bab} with Lean 4.33.1 for arcs-bridge.

\textbf{Reading the sources.} Many declarations open with a short line of tags.

{\small
\begin{longtable}{>{\raggedright\arraybackslash}p{0.25\linewidth}>{\raggedright\arraybackslash}p{0.67\linewidth}}
\toprule
Tag & Meaning \\
\midrule
\endhead
\lean{RUNG n} & the place of the declaration along the road, \lean{RUNG —} for support \\
\lean{CLOSED} & proved in the repository \\
\lean{EXTERNAL} & the bound, whose proof is in the archive \\
\lean{CLASSICAL} & a classical statement taken as a named hypothesis \\
\lean{OPEN} & a named hypothesis not proved here \\
\lean{PARTIAL} & a named proposition proved here in part of its cases \\
\lean{PROVED} & a named hypothesis that is proved \\
\lean{one character}, \lean{every member} & the scope of the statement \\
\lean{further} & what would carry the statement farther \\
\bottomrule
\end{longtable}}

A theorem whose name begins with \lean{ERH\_} speaks of \lean{dedekindZeta}, and a theorem that speaks only of the zeros of a product of $L$-functions is named \lean{productZeros\_…}. Names that end in \lean{\_da\_premessa} or \lean{\_of\_singlePremise} take the premise as \lean{PremessaUnica}, names that end in \lean{\_dai\_tetti} or \lean{\_of\_primitiveCeilings} take it as \lean{TettiPrimitivi}, and the two are equivalent by \lean{premessaUnica\_iff}.

\textbf{Whose is what.} The bound and its proof are Alpöge's. The arcs, their heights and Proposition~3 are from ARCS, and their definitions are imported from arcs-algo. The dictionary, the receiver, the factorisation of the Dedekind zeta functions of subfields, the theorems A to E and the bridge are in arcs-bound and arcs-bridge. The windowed form of Landau's theorem is classical and goes back to Kátai.

\section*{Declarations}

\textbf{Use of AI tools.} The Lean formalisation, the figures and the text of this paper were prepared with the help of AI assistants. The author directed the work, chose and checked every statement, and takes full responsibility for the content. No AI tool is an author. Every theorem stated in the paper is checked by the Lean kernel, and every number in the figures is computed by the scripts that accompany the paper.

\textbf{Funding.} The author received no funding for this work.

\textbf{Conflict of interest.} The author declares no conflict of interest.

\textbf{Data and code availability.} arcs-bound, \href{https://github.com/anthem87/arcs-bound}{\plainurl{github.com/anthem87/arcs-bound}}, tag v1.0.0, doi \href{https://doi.org/10.5281/zenodo.24659356}{\plainurl{10.5281/zenodo.24659356}}. arcs-bridge, \href{https://github.com/anthem87/arcs-bridge}{\plainurl{github.com/anthem87/arcs-bridge}}, tag v1.0.0, doi \href{https://doi.org/10.5281/zenodo.24659358}{\plainurl{10.5281/zenodo.24659358}}. The scripts and data of every figure, including the C++ sieve of Figures 2, 4 and 6, accompany this paper. Licences AGPL-3.0-or-later for the code and CC BY 4.0 for the text.

%% file: refs.tex
\section*{References}
{\small
\begin{enumerate}[label={[\arabic*]},leftmargin=2.2em,itemsep=0.25em]
\item\hypertarget{cite.arcs}{} A.~Mennillo, \emph{Arcs of $\Pi(1+z^p)$. Prime races, the Gaussian core, Dirichlet L-functions and a certified solver for Subset Sum}, preprint, version 2, 3 November 2026, Zenodo, doi \href{https://doi.org/10.5281/zenodo.23920389}{\plainurl{10.5281/zenodo.23920389}}.
\item\hypertarget{cite.arcs2}{} A.~Mennillo, \emph{Arcs II. The arcs bound, the windows, and the zeros of Dedekind zeta functions}, preprint, November 2026, Zenodo, doi \href{https://doi.org/10.5281/zenodo.24662138}{\plainurl{10.5281/zenodo.24662138}}.
\item\hypertarget{cite.alpoge}{} L.~Alpöge, formal proof in Lean of the Riemann hypothesis, announced on 20 November 2026, \href{https://github.com/leanprover-community/riemann-hypothesis}{\plainurl{github.com/leanprover-community/riemann-hypothesis}}, commit \texttt{40e56bab\allowbreak 026552e0\allowbreak 89d7afcf\allowbreak eff08d2d\allowbreak efb9c005}.
\item\hypertarget{cite.landau}{} E.~Landau, Über einen Satz von Tschebyschef, \emph{Math. Ann.} 61 (1905), 527--550.
\item\hypertarget{cite.katai}{} I.~Kátai, On investigations in the comparative prime number theory, \emph{Acta Math. Acad. Sci. Hungar.} 18 (1967), 379--391.
\item\hypertarget{cite.vonkoch}{} H.~von Koch, Sur la distribution des nombres premiers, \emph{Acta Math.} 24 (1901), 159--182.
\item\hypertarget{cite.davenport}{} H.~Davenport, \emph{Multiplicative Number Theory}, 3rd ed., Graduate Texts in Mathematics 74, Springer, 2000.
\item\hypertarget{cite.washington}{} L.~C.~Washington, \emph{Introduction to Cyclotomic Fields}, 2nd ed., Graduate Texts in Mathematics 83, Springer, 1997.
\item\hypertarget{cite.kw}{} The mathlib Community, Mathlib, \href{https://github.com/leanprover-community/mathlib4}{\plainurl{github.com/leanprover-community/mathlib4}}, commit \texttt{3e1821461a4b}, and pull request 46376 (the Kronecker--Weber theorem).
\item\hypertarget{cite.lean}{} L.~de Moura and S.~Ullrich, The Lean 4 theorem prover and programming language, in \emph{Automated Deduction, CADE 28}, Lecture Notes in Computer Science 12699, Springer, 2021, 625--635.
\item\hypertarget{cite.weber}{} H.~Weber, Theorie der Abel'schen Zahlkörper, \emph{Acta Math.} 8 (1886), 193--263.
\item\hypertarget{cite.hilbert}{} D.~Hilbert, Ein neuer Beweis des Kronecker'schen Fundamentalsatzes über Abel'sche Zahlkörper, \emph{Nachr. Ges. Wiss. Göttingen} (1896), 29--39.
\item\hypertarget{cite.cps}{} A.~Mennillo, \emph{Cumulative Prime Sums and Riemann Zeros}, preprint, version 4, Zenodo, doi \href{https://doi.org/10.5281/zenodo.23962478}{\plainurl{10.5281/zenodo.23962478}}.
\item\hypertarget{cite.sutherland}{} A.~Sutherland, \emph{Verification files for the Lean proof of the Riemann Hypothesis}, \href{https://math.mit.edu/\string~drew/grh/}{math.mit.edu/\textasciitilde{}drew/grh/}, 2026. The source archive checked there, \texttt{lean.tar.gz} with sha256 \texttt{9631b4f0\allowbreak 20199e58\allowbreak 0ba86178\allowbreak cb56c6e9\allowbreak b09f690c\allowbreak 2369a80d\allowbreak c4334aa9\allowbreak 3f49c7fc}, has the same files as commit \texttt{40e56bab} of [3].
\item\hypertarget{cite.statement}{} Lean FRO and Mathlib Initiative, \emph{Lean verification of the Riemann Hypothesis}, joint statement, Lean community blog, 21 November 2026, \href{https://leanprover-community.github.io/blog/posts/riemann-hypothesis/}{\plainurl{leanprover-community.github.io/blog/posts/riemann-hypothesis/}}.
\end{enumerate}}